\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,longtable,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH,linktoc=all}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newtheorem*{theorem*}{Theorem}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\newtheorem*{corollary*}{Corollary}
\numberwithin{equation}{section}
\newcommand{\resultref}[1]{\hyperref[#1]{\textbf{Theorem~\ref*{#1}}}}
\newcommand{\proofref}[1]{\hyperref[#1]{p.~\pageref*{#1}}}
\newcommand{\readinglink}[2]{\hyperref[#1]{\textcolor{Blue}{#2}}}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\N}{\mathbb N}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\vr}{vr}
\DeclareMathOperator{\ovr}{ovr}

\newcommand{\ind}{\mathbf1}

\newcommand{\C}{\mathbb C}
\newcommand{\K}{\mathcal K}
\newcommand{\cb}{\mathrm{cb}}
\newcommand{\HS}{\mathrm{HS}}

\DeclareMathOperator{\diag}{diag}

\newcommand{\Te}{T_{\!e}}

\title[Canonical trace forms and complete matrix models]{Canonical trace forms and the sharp dimension\\of complete matrix models}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{14 December 2026}
\hypersetup{pdftitle={Canonical trace forms and the sharp dimension of complete matrix models},pdfauthor={Eren Ercan}}
\begin{document}
\begin{abstract}
The matrix norms of a finite-dimensional space of compact operators determine a canonical reducing summand. We show that this summand minimizes every positive singular-value statistic at every amplification and, when its Hilbert--Schmidt form is finite, determines all compatible trace forms: they are precisely its positive enlargements. We construct complete matrix models with side lengths $O(\varepsilon^{-1}r^2\rho_0)$, preserving the canonical trace form, and show that the dependence $r^2\rho_0$ is necessary at fixed distortion. A prescribed larger trace form adds an accuracy-independent cost. Spectral truncation gives finite models for every compact source, including spaces with no Hilbert--Schmidt realization. The same canonical spectra control Gaussian small balls, the outer volume ratios of all Banach subquotients, and martingale type. We characterize finite completely isometric realizations and determine their two smallest side lengths. For finite positive operator-valued sources, we also characterize completely positive extensions that preserve every source function in a specified matrix corner. The residual criterion uses matrices of the added corner dimension and bounds the additional dilation dimension. For scalar sources with vanishing third moments, a covariance-dependent square factorization gives a semidefinite sufficient condition. It realizes every selfadjoint contraction tuple with zero prescribed corner at scale $\sqrt3/(2\sqrt d)$ for the uniform cube. Two observables admit the stronger universal scale $(\sqrt5-1)/2$, obtained after a common involution dilation. We exhibit two $3\times3$ involutions whose exact optimal scale is the root $\tau=0.689230422\ldots$ of an explicit cubic, strictly below $1/\sqrt2$. Their optimal positive operator-valued measure is unique and has smallest Naimark dilation dimension $7$. Optimizing over every real $3\times3$ involution pair gives the exact class constant $\tau_*=0.6892295439\ldots$, determined by a sextic, with a unique worst parameter and unique optimal effects. A necessary loss of order $\sqrt d$ persists even for identical target observables.
\end{abstract}
\maketitle
{\fontsize{9.5}{10.5}\selectfont\tableofcontents}
\clearpage
\medskip
\noindent\textbf{Results and proofs.} The complex dimension is $r$. The canonical largest stable rank is $\rho_0$; all traces are unnormalized.
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.23\textwidth}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.20\textwidth}@{}}
\toprule
Input & Conclusion & Statement and proof\\\midrule
Compact complete realization & A canonical reducing summand; all singular-value minima & \hyperref[thm:canonical]{Theorem~\ref*{thm:canonical}}, \proofref{proof:canonical}\\
A finite trace form $h$ & Realizable iff $h\succeq h_0$; a finite diagonal correction & \hyperref[thm:trace-cone]{Theorem~\ref*{thm:trace-cone}}, \proofref{proof:trace-cone}\\
An $r$-dimensional compact source & Spectral-count finite models at every matrix level & \hyperref[thm:spectral-model]{Theorem~\ref*{thm:spectral-model}}, \proofref{proof:spectral-model}\\
A Hilbert--Schmidt source & $O(\varepsilon^{-1}r^2\rho_0)$ sides; fixed-distortion lower order $r^2\rho_0$ & \hyperref[cor:intrinsic-model]{Corollary~\ref*{cor:intrinsic-model}}; \hyperref[thm:sharp-lower]{Theorem~\ref*{thm:sharp-lower}}\\
Finite canonical blocks & Smallest norm-preserving sides and a finite amplification test & \hyperref[thm:finite-criterion]{Theorem~\ref*{thm:finite-criterion}}; \hyperref[prop:finite-test]{Proposition~\ref*{prop:finite-test}}\\
A compact Gaussian series & A small-ball profile from all variance scales & \hyperref[thm:spectral-small-ball]{Theorem~\ref*{thm:spectral-small-ball}}, \proofref{proof:spectral-small-ball}\\
Any Banach subquotient & Outer volume controlled by canonical moments or contact spectra & \hyperref[thm:canonical-volume]{Theorem~\ref*{thm:canonical-volume}}, \proofref{proof:canonical-volume}\\
A finite positive source and a fixed corner & Exact residual matrix criterion; at most $(d+1)q^2$ added dilation dimensions & \hyperref[CMR-thm:corner-criterion]{Theorem~\ref*{CMR-thm:corner-criterion}}, \proofref{CMR-proof:corner-criterion}\\
A scalar source with zero third moments & Covariance-dependent square factorization and an operator semidefinite certificate & \hyperref[CMR-thm:covariance-square-extension]{Theorem~\ref*{CMR-thm:covariance-square-extension}}, \proofref{CMR-proof:covariance-square-extension}\\
A uniform sign source corner & Scale $\sqrt3/(2\sqrt d)$; two observables at $(\sqrt5-1)/2$ in every complex dimension & \hyperref[CMR-cor:improved-corner-scale]{Corollary~\ref*{CMR-cor:improved-corner-scale}}; \hyperref[CMR-thm:golden-two-source]{Theorem~\ref*{CMR-thm:golden-two-source}}\\
Real $3\times3$ involution pairs & Exact class optimum $\tau_*$; unique worst pair, unique effects and minimum dilation dimension $7$ & \hyperref[CMR-thm:real-three-involution-class]{Theorem~\ref*{CMR-thm:real-three-involution-class}}, \proofref{CMR-proof:real-three-involution-class}\\
Amplifications, tensors and martingales & Trace bounds, subquotient geometry and dimension-free type estimates & Sections~\ref{sec:stability}--\ref{sec:type}\\
\bottomrule
\end{tabularx}
\end{center}

\section{The matrix norms determine a least representation}
An operator space $E$ is a linear space equipped with the operator norms of all matrices $M_m(E)$ over it. We work with finite-dimensional complex operator spaces which admit a completely isometric realization in the compact operators $\K(H,K)$. A map is \emph{completely contractive} if its entrywise amplification is contractive for every $m$; it is \emph{completely isometric} if every amplification preserves norm. Write $S_p(H,K)$ for the operators with $p$-summable singular values.

For a Hilbert--Schmidt realization $\iota$, the additional Hermitian form is
\begin{equation}\label{eq:physical-form}
 h_\iota(x,y)=\tr\bigl(\iota(x)^*\iota(y)\bigr),\qquad
 \rho(h_\iota)=\sup_{\|x\|\le1}h_\iota(x,x).
\end{equation}
The second quantity is the largest stable rank of the whole represented space. Its definition includes every linear combination of the coefficients.

The matrix and volume arguments in \cite[Sections~8--9]{Ercan} make the interaction between operator norm and trace geometry central to vector balancing. The present paper identifies which part of that geometry is forced by the matrix norms. Finite-dimensional approximation of operator spaces is classical~\cite{PisierExact}; here the canonical trace form determines a quantitative model size and separates the cost of additional trace data.

\begin{theorem}[Canonical summand and spectral minima]\label{thm:canonical}
There is a completely isometric compact realization $j$, unique up to fixed left and right unitaries, such that every completely isometric compact realization has a reducing decomposition
\begin{equation}\label{eq:canonical-summand}
 \boxed{\quad\iota(x)\simeq j(x)\oplus\psi(x)\quad(x\in E),\quad}
\end{equation}
where $\psi$ is a compact-valued complete contraction. Zero domain and range summands may be removed. At every matrix level, the nonzero singular values of $j^{(m)}X$ form a submultiset of those of $\iota^{(m)}X$. Consequently, for every $g:[0,\infty)\to[0,\infty]$ with $g(0)=0$,
\begin{equation}\label{eq:all-spectral-minima}
 \sum_\ell g\bigl(s_\ell(j^{(m)}X)\bigr)
 \le\sum_\ell g\bigl(s_\ell(\iota^{(m)}X)\bigr).
\end{equation}
The canonical ternary envelope is a finite direct sum
\begin{equation}\label{eq:canonical-envelope}
 \Te(E)=\bigoplus_{\alpha=1}^{N}\K(H_\alpha,K_\alpha).
\end{equation}
Its individual domain or range spaces may be infinite-dimensional.
\end{theorem}

The ternary envelope and compact-operator decomposition are established operator-space structure. For finite matrix sources, the reducing-summand assertion and the separate smallest sides are the ball-minimal spectraball theorem of Helton--Klep--McCullough--Vol\v ci\v c~\cite[Lemma~3.2(9)]{HKMV}. We give the compact argument below because it also identifies the trace cone, the spectral minima and the quantitative parameters used in this paper.

If $j(E)\subset S_2$, define
\begin{equation}\label{eq:canonical-trace}
 h_0(x,y)=\tr(j(x)^*j(y)),\qquad
 \rho_0(E)=\sup_{\|x\|\le1}h_0(x,x).
\end{equation}
Then $h_0$ is the least trace form among all compact completely isometric realizations. It simultaneously minimizes every covariance cost: for any positive coefficient covariance $\Gamma$ and any basis $(e_i)$,
\begin{equation}\label{eq:covariance-minimum}
 \min_\iota\E\Big\|\iota\Big(\sum_i Z_i e_i\Big)\Big\|_\HS^2
 =\tr(\Gamma G_0),\qquad (G_0)_{ij}=h_0(e_i,e_j).
\end{equation}
The same $j$ attains this minimum for every $\Gamma$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1.3cm,y=1.08cm]
\node[anchor=west,font=\bfseries\large,text=Ink] at (0,3.85) {Every realization contains the same singular values};
\fill[Teal!12,rounded corners=3pt] (0,1.15) rectangle (4.8,3.25);
\draw[Teal,very thick,rounded corners=3pt] (0,1.15) rectangle (4.8,3.25);
\node[Teal,font=\bfseries] at (2.4,2.90) {Canonical summand $j$};
\foreach \x/\h in {0.6/1.1,1.25/.83,1.90/.62,2.55/.43,3.20/.25,3.85/.13}
 {\fill[Teal] (\x,1.40) rectangle +(0.33,\h);}
\node at (2.4,.78) {$h_0,\quad\rho_0$};
\node[font=\Large] at (5.35,2.15) {$\oplus$};
\fill[Amber!10,rounded corners=3pt] (5.9,1.15) rectangle (9.5,3.25);
\draw[Amber,thick,rounded corners=3pt] (5.9,1.15) rectangle (9.5,3.25);
\node[Amber,font=\bfseries,align=center,text width=4.0cm] at (7.7,2.90) {Additional block $\psi$};
\foreach \x/\h in {6.35/.72,7.00/.49,7.65/.32,8.30/.19}
 {\fill[Amber] (\x,1.40) rectangle +(0.33,\h);}
\node at (7.7,.78) {$h-h_0\succeq0$};
\draw[-{Latex[length=3mm]},thick,Blue] (2.4,.35)--(2.4,-.38);
\draw[-{Latex[length=3mm]},thick,Amber] (7.7,.35)--(7.7,-.38);
\node[align=center,text width=4.7cm] at (2.4,-.92)
 {Complete norm model\\$O(\varepsilon^{-1}r^2\rho_0)$ sides};
\node[align=center,text width=4.4cm] at (7.7,-.92)
 {Prescribed trace correction\\$k(1+\eta)$ scalar entries};
\draw[Ink,thin] (0,-1.55)--(9.5,-1.55);
\node[align=center,text width=10cm] at (4.75,-2.05)
 {$\displaystyle \iota^{(m)}X\simeq j^{(m)}X\oplus\psi^{(m)}X\qquad$for every $m$ and every $X$};
\end{tikzpicture}
\caption{The bars represent singular-value multisets. The left block occurs as a reducing summand of every compact completely isometric realization, so all positive spectral statistics have a common minimum. For $b=h-h_0$, the right trace correction uses $k=\rank b$ and $\eta=\sup_{\|x\|\le1}b(x,x)$. Its cost is independent of $\varepsilon$.}
\label{fig:canonical-costs}
\end{figure}

\begin{theorem}[All compatible trace forms]\label{thm:trace-cone}
Assume $h_0$ is finite. A Hermitian form $h$ on $E$ is the trace form of a completely isometric Hilbert--Schmidt realization if and only if
\begin{equation}\label{eq:trace-cone}
 \boxed{h\succeq h_0.}
\end{equation}
For $b=h-h_0\succeq0$, put $k=\rank b$ and $\eta=\sup_{\|x\|\le1}b(x,x)$. The form $h$ is realized by adjoining to $j$ a diagonal complete contraction with at most $k(1+\eta)$ entries. When $b=0$, the realization is $j$ up to left and right unitaries. Moreover,
\begin{equation}\label{eq:block-count}
 N\le r\rho_0(E).
\end{equation}
If $j(E)\not\subset S_2$, no Hilbert--Schmidt completely isometric realization exists.
\end{theorem}

\section{Proof of the canonical decomposition and the trace cone}
\label{sec:canonical-proof}
A ternary ring of operators, or TRO, is a norm-closed space closed under $xy^*z$. The TRO generated by a compact realization is compact. Its linking algebra is a C*-algebra of compact operators, hence a $c_0$ sum of compact-operator algebras. Its off-diagonal corner has the spatial form
\begin{equation}\label{eq:compact-decomposition}
 T_\iota=\bigoplus_{\alpha\in I}^{c_0}\K(H_\alpha,K_\alpha),\qquad
 \iota(x)\simeq\bigoplus_{\alpha\in I}x_\alpha\otimes I_{m_\alpha}.
\end{equation}
The positive multiplicities $m_\alpha$ are finite, since a nonzero compact operator cannot occur with infinite multiplicity. These standard compact-algebra facts and their use for compact tuples are recorded in~\cite[Section~1]{PasserShalit}.

\begin{proof}[Proof of Theorem~\ref{thm:canonical}]\label{proof:canonical}
The universal property of the ternary envelope gives an onto triple morphism $T_\iota\to\Te(E)$ agreeing with the canonical embedding on $E$; see~\cite[Section~2.6]{FHL}. Every ternary ideal in~\eqref{eq:compact-decomposition} is a sum of component ideals, and each compact rectangle is simple. The quotient therefore retains a subset of components. Keep one copy of each retained component. Their direct sum is $j$; all other copies and components form $\psi$. This gives the fixed spatial decomposition~\eqref{eq:canonical-summand}. Each remaining component is completely contractive, so the same is true of $\psi$. At every level, singular-value multisets add under orthogonal direct sums, proving~\eqref{eq:all-spectral-minima}.

It remains to show that only finitely many canonical components occur. Choose an Auerbach basis $e_1,\ldots,e_r$ of $E$, with coordinate functionals $\phi_i$ of norm one. Scalar functionals satisfy
\begin{equation}\label{eq:scalar-cb}
 \|\phi^{(m)}(X)\|\le\|\phi\|\,\|X\|.
\end{equation}
Indeed, evaluate between unit vectors $u,v\in\C^m$ and apply $\phi$ to $(u^*\otimes I)X(v\otimes I)\in E$. Thus
\[
 \|j_\alpha\|_\cb\le\sum_{i=1}^r\|j_\alpha(e_i)\|\longrightarrow0
\]
along the $c_0$ components. Every component of the envelope has complete restriction norm one: if it had norm strictly below one, deleting it would preserve all matrix norms on $E$, contradicting the envelope property. Hence only finitely many remain. The uniqueness of the envelope, followed by the spatial uniqueness of a multiplicity-one compact representation, proves the stated uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:trace-cone}]\label{proof:trace-cone}
The decomposition gives $h_\iota=h_0+h_\psi\succeq h_0$. Equality forces every matrix entry of $\psi$ to vanish, proving rigidity. It also excludes a Hilbert--Schmidt realization when the canonical trace is infinite.

Conversely factor $b(x,y)=\sum_{\ell=1}^k\overline{f_\ell(x)}f_\ell(y)$, put $c_\ell=\|f_\ell\|$ and $n_\ell=\lceil c_\ell^2\rceil$, omitting zero functionals. Let $D(x)$ have $n_\ell$ diagonal copies of $f_\ell(x)/\sqrt{n_\ell}$. Equation~\eqref{eq:scalar-cb} shows that $D$ is completely contractive, while
\[
 \tr D(x)^*D(y)=b(x,y),\qquad
 \dim D=\sum_\ell n_\ell\le k(1+\eta).
\]
Thus $j\oplus D$ realizes $h$.

For the component count, choose an $h_0$-orthonormal basis $(e_i)$ and set $w_\alpha=\sum_i\|j_\alpha(e_i)\|_\HS^2$. Then $\sum_\alpha w_\alpha=r$. Each scalar entry functional $f_{ab}$ of $j_\alpha$ obeys
\[
 \|f_{ab}\|^2\le\rho_0\sum_i|f_{ab}(e_i)|^2.
\]
The norm of a block matrix is bounded by the square root of the sum of the squared block norms. Applying~\eqref{eq:scalar-cb} entrywise, and then finite truncation if necessary, gives
\[
 \|j_\alpha\|_\cb^2\le\rho_0w_\alpha.
\]
Every component has complete restriction norm one, so $w_\alpha\ge1/\rho_0$. Summation proves~\eqref{eq:block-count}.
\end{proof}

\begin{corollary}[Every covariance and variance spectrum]\label{cor:variance-minimum}
For every coefficient tuple and positive covariance, the canonical realization minimizes both nonzero variance spectra by multiset inclusion, while preserving both variance operator norms. It minimizes every nonnegative spectral trace whose test function vanishes at zero, simultaneously at every amplification. When $h_0$ is finite, fix a basis with canonical Gram matrix $G_0$. Every nonempty family $\mathcal C$ of positive covariances satisfies
\[
 \inf_\iota\sup_{\Gamma\in\mathcal C}\tr(\Gamma G_\iota)
 =\sup_{\Gamma\in\mathcal C}\tr(\Gamma G_0).
\]
For Hermitian $Q$, the admissible trace cone has support formula
\begin{equation}\label{eq:trace-dual-cone}
 \inf_{G\succeq G_0}\tr(QG)=
 \begin{cases}\tr(QG_0),&Q\succeq0,\\-\infty,&Q\not\succeq0.\end{cases}
\end{equation}
In particular, every incompatible proposed trace form has a rank-one coefficient witness.
\end{corollary}
\begin{proof}
For coefficients $a_i$ and a positive covariance $\Gamma$, factor $\Gamma=RR^*$ and apply~\eqref{eq:canonical-summand} to the linear combinations determined by the columns of $R$. Both variance operators then split:
\begin{equation}\label{eq:variance-summands}
 V_L^\iota(\Gamma)=V_L^j(\Gamma)\oplus V_L^\psi(\Gamma),\qquad
 V_R^\iota(\Gamma)=V_R^j(\Gamma)\oplus V_R^\psi(\Gamma).
\end{equation}
Their operator norms are unchanged because complete isometry preserves row and column norms. Their spectra, spectral counts and nonnegative spectral traces are minimized by $j$. This proves~\eqref{eq:covariance-minimum} and shows that it holds for every covariance in a family at once, including posterior covariances.
The least-form property gives the displayed infimum over families, attained at $j$. If $Q\succeq0$, it also proves~\eqref{eq:trace-dual-cone}. Otherwise choose $v$ with $v^*Qv<0$ and take $G=G_0+t vv^*$ as $t\to\infty$.
\end{proof}

\section{Finite models from the two variance spectra}
\label{sec:models}
Choose an operator-norm Auerbach basis $a_1,\ldots,a_r$ of the canonical realization and define
\begin{equation}\label{eq:Auerbach-variances}
 V_L=\sum_i a_i a_i^*,\qquad V_R=\sum_i a_i^*a_i.
\end{equation}
Both are positive compact operators. For $p\ge1$ put
\begin{equation}\label{eq:Theta}
 \Theta_p(E)=\sup_{\|a\|\le1}\tr|j(a)|^{2p}\in[1,\infty].
\end{equation}
It is the smallest possible uniform $S_{2p}$ budget over compact completely isometric realizations, simultaneously for every $p$. It decreases with $p$, and $\Theta_1=\rho_0$ when finite.

\begin{theorem}[Finite models with spectral-count side lengths]\label{thm:spectral-model}
Let $0<\varepsilon<1$ and $\zeta=2\varepsilon-\varepsilon^2$. There is a complete contraction $T_0:E\to M_{s,t}$ such that
\begin{equation}\label{eq:complete-model}
 (1-\varepsilon)\|X\|\le\|T_0^{(m)}X\|\le\|X\|
 \qquad(m\ge1,\ X\in M_m(E)),
\end{equation}
with
\begin{equation}\label{eq:spectral-side-count}
 s=\#\{\lambda(V_L)\ge\zeta/(2r)\},\qquad
 t=\#\{\lambda(V_R)\ge\zeta/(2r)\}.
\end{equation}
In particular, for every $p\ge1$ with $\Theta_p(E)<\infty$,
\begin{equation}\label{eq:moment-side-count}
 s,t\le(2r^2/\zeta)^p\Theta_p(E).
\end{equation}
This construction applies to every finite-dimensional compact source.
\end{theorem}

\begin{proof}\label{proof:spectral-model}
Let $P,Q$ be the spectral projections in~\eqref{eq:spectral-side-count}. They have finite rank. Write $X=\sum_i X_i\otimes a_i$. By~\eqref{eq:scalar-cb},
\[
 \|X_i\|\le\|X\|,\qquad
 \Big\|\sum_iX_iX_i^*\Big\|,\ \Big\|\sum_iX_i^*X_i\Big\|\le r\|X\|^2.
\]
The row--column factorization of the tensor sum gives
\begin{equation}\label{eq:two-remainders}
 \|(I\otimes(I-P))X\|^2\le\frac\zeta2\|X\|^2,
 \qquad\|X(I\otimes(I-Q))\|^2\le\frac\zeta2\|X\|^2.
\end{equation}
For the first inequality use the row of $(I-P)a_i$ and the column of $X_i$, after interchanging tensor factors; the row norm squared is at most $\zeta/(2r)$. The other inequality is its adjoint version.

The two orthogonal decompositions give a squared-norm estimate:
\begin{align*}
 \|X\|^2&\le\|(I\otimes P)X\|^2+
                     \|(I\otimes(I-P))X\|^2,\\
 \|(I\otimes P)X\|^2&\le\|(I\otimes P)X(I\otimes Q)\|^2+
                     \|(I\otimes P)X(I\otimes(I-Q))\|^2.
\end{align*}
Therefore $T_0(a)=PaQ$ satisfies
$\|T_0^{(m)}X\|^2\ge(1-\zeta)\|X\|^2=(1-\varepsilon)^2\|X\|^2$.
It is a complete contraction because it is an orthogonal compression.

Convexity of $B\mapsto\tr B^p$ on positive operators yields
\[
 \tr V_L^p,\ \tr V_R^p
 \le r^{p-1}\sum_i\tr|a_i|^{2p}\le r^p\Theta_p(E).
\]
Counting eigenvalues above $\zeta/(2r)$ proves~\eqref{eq:moment-side-count}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\fill[Teal!10] (0,0) rectangle (4.2,3.1);
\draw[Teal,very thick] (0,0) rectangle (4.2,3.1);
\draw[Blue,thick] (0,2.05)--(4.2,2.05) (2.1,2.05)--(2.1,3.1);
\fill[Blue!18] (0,2.05) rectangle (2.1,3.1);
\node at (1.05,2.58) {$PXQ$};
\node[font=\footnotesize] at (3.15,2.58) {$PX(I-Q)$};
\node at (2.1,1.0) {$(I-P)X$};
\node[anchor=west,text width=5.4cm,align=left] at (4.8,2.55)
 {$\|X\|^2\le\|PXQ\|^2$\\[4pt]
 $\quad+\|PX(I-Q)\|^2$\\[4pt]
 $\quad+\|(I-P)X\|^2$};
\node[anchor=west,text width=5.5cm,align=left] at (4.8,.65)
 {Each discarded variance is at most $\zeta/(2r)$.\\[4pt]
 Thus $\|PXQ\|^2\ge(1-\zeta)\|X\|^2$.};
\node[align=center,text width=10cm] at (5,-.65)
 {The same $P,Q$ work at every matrix level. Squared orthogonal losses give the $\varepsilon^{-1}$ side count.};
\end{tikzpicture}
\caption{The compression estimate uses two orthogonal decompositions. Adding the two unsquared error norms would lose another power of the accuracy.}
\label{fig:squared-compression}
\end{figure}

\begin{lemma}[Finite trace restoration]\label{lem:trace-restoration}
Let $S:E\to M_{s,t}$ be a complete contraction whose trace form $h_S$ satisfies $h_S\preceq h$. If $b=h-h_S$ has rank $k$ and $\eta=\sup_{\|x\|\le1}b(x,x)$, then $S$ has a direct-sum extension preserving $h$, still completely contractive, with at most $k(1+\eta)$ extra rows and columns. Every lower matrix-norm bound for $S$ is preserved.
\end{lemma}
\begin{proof}
Adjoin the diagonal map constructed in the proof of Theorem~\ref{thm:trace-cone}. Direct sums take the maximum of the operator norms and add trace forms. Equality of the coefficient forms gives equality of Hilbert--Schmidt norms at every amplification by summing over the entries.
\end{proof}

\begin{corollary}[Intrinsic norm cost and a prescribed trace form]\label{cor:intrinsic-model}
Assume $\rho_0(E)<\infty$. For every $0<\varepsilon<1$, there is a complete contraction satisfying~\eqref{eq:complete-model}, preserving $h_0$, and having
\begin{equation}\label{eq:intrinsic-model}
 s,t\le\frac{2r^2\rho_0}{2\varepsilon-\varepsilon^2}+2r\rho_0
 \le4\varepsilon^{-1}r^2\rho_0.
\end{equation}
For a prescribed admissible form $h=h_0+b$, with $k=\rank b$ and $\eta=\sup_{\|x\|\le1}b(x,x)$, the same conclusions hold with $h$ in place of $h_0$ and
\begin{equation}\label{eq:prescribed-model}
 \boxed{s,t\le4\varepsilon^{-1}r^2\rho_0+k(1+\eta).}
\end{equation}
All these maps preserve the corresponding Hilbert--Schmidt norms at every matrix level. They induce the same complete distortion bound on every subspace and quotient, and on every finite sequence of such operations.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:spectral-model} with $p=1$ gives the first term of~\eqref{eq:intrinsic-model}. Its compressed form is at most $h_0$; the missing form has rank at most $r$ and unit-ball maximum at most $\rho_0$. Since $\rho_0\ge1$, Lemma~\ref{lem:trace-restoration} adds at most $2r\rho_0$ sides. Apply the same lemma a second time to $b$, proving~\eqref{eq:prescribed-model}. For quotients apply the two norm inequalities to $X+Y$ and take the infimum over all matrices $Y$ over the quotient kernel. Restrictions preserve them directly.
\end{proof}

\begin{corollary}[Complete trace-class quotient models]\label{cor:dual-quotient-model}
Let $S_1^{t,s}$ denote the operator-space predual of $M_{s,t}$. The map in Corollary~\ref{cor:intrinsic-model} has an adjoint surjection
\[
 q:S_1^{t,s}\longrightarrow E^*,\qquad
 \|\bar q\|_{\cb}\le1,\quad
 \|\bar q^{-1}\|_{\cb}\le(1-\varepsilon)^{-1},
\]
where $\bar q$ is induced on $S_1^{t,s}/\ker q$. Conversely, every such quotient model gives a complete embedding of $E$ into $M_{s,t}$ with these bounds. Thus the fixed-distortion side order $r^2\rho_0$ is sharp for the dual quotient problem as well.
\end{corollary}
\begin{proof}
Factor $T$ through its range $T(E)$. Restriction from $S_1^{t,s}$ to $T(E)^*$ is a complete quotient: the matrix-valued extension theorem used in the factorization of~\cite[Theorem~13.3]{PisierGrothendieck} extends each dual matrix with its norm unchanged. The adjoint of $E\to T(E)$ has the same completely bounded upper and inverse norms. Conversely, taking adjoints identifies the dual of the quotient with its annihilator and gives the claimed embedding. Apply Theorem~\ref{thm:sharp-lower} for the lower bound.
\end{proof}

\begin{proposition}[Diagonal sources]\label{prop:diagonal-model}
An $r$-dimensional space of diagonal Hilbert--Schmidt operators of largest stable rank $\rho$ has a diagonal completely isometric realization preserving its trace form with at most $3r\rho$ entries. The order $r\rho$ is necessary.
\end{proposition}
\begin{proof}
Choose an orthonormal basis $B_i$ for the given trace form, and for each diagonal coordinate put $w_j=\sum_i|B_i(j)|^2$. Then $\sum_jw_j=r$, and the $j$-th coordinate functional has squared norm at most $\rho w_j$. Keep the coordinates $w_j\ge1/\rho$, at most $r\rho$ of them. The omitted coordinate norms have supremum strictly below one, because $(w_j)$ is summable. Equation~\eqref{eq:scalar-cb} then implies that the kept coordinates determine every amplified norm. Their trace deficit is positive and is restored with at most $2r\rho$ diagonal entries.

For the lower order, choose a signed-permutation invariant $1/2$-net $u_1,\ldots,u_N$ on the real sphere in $\R^r$, and put $A(x)=\diag(\langle u_j,x\rangle)$. Then
\[
 \sum_ju_ju_j^{\mathsf T}=(N/r)I,
 \qquad\|A(x)\|_\HS^2=(N/r)\|x\|_2^2.
\]
The real net lower bound is $7\|x\|_2/8$. For complex $x$, apply it to its real or imaginary part, giving $\rho(E_\C)\asymp N/r$. For an explicit Clifford family, take the Pauli matrices
\[
 \sigma_x=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 \sigma_y=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\quad
 \sigma_z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
With $k=\lceil r/2\rceil$, the first $r$ of
$\sigma_z^{\otimes(j-1)}\otimes\sigma_x\otimes I^{\otimes(k-j)}$ and
$\sigma_z^{\otimes(j-1)}\otimes\sigma_y\otimes I^{\otimes(k-j)}$,
$1\le j\le k$, are Hermitian matrices $\Gamma_i$ of size $q=2^k$ satisfying
$\Gamma_i\Gamma_j+\Gamma_j\Gamma_i=2\delta_{ij}I$.
The amplified element $W=\sum_i\Gamma_i\otimes A(e_i)$ satisfies $\|W\|=1$ and $\|W\|_\HS^2=qN$. A trace-preserving complete contraction into $M_{s,t}$ therefore has $qN\le q\min(s,t)$, hence $\min(s,t)\ge N\asymp r\rho$.
\end{proof}

\section{The sharp uniform dimension dependence}
\label{sec:lower}
The next lower bound permits arbitrary complete contractions and does not impose a trace condition. Together with~\eqref{eq:intrinsic-model}, it determines the uniform dependence on $r$ and the stable-rank budget at fixed distortion, along a family with arbitrarily large stable rank.

\begin{theorem}[A quantum-expander lower bound]\label{thm:sharp-lower}
There are universal constants $r_0,c,C$ such that, for every integer $r\ge r_0$ and every sufficiently large $d$ depending on $r$, there is an $r$-dimensional complex matrix space $E_{r,d}$ with
\begin{equation}\label{eq:lower-stable-rank}
 c\,d/r^2\le\rho_0(E_{r,d})\le\rho(E_{r,d})\le C\,d/r^2.
\end{equation}
If $T:E_{r,d}\to M_{s,t}$ is completely contractive and
$\|T^{(m)}X\|\ge\frac12\|X\|$ at every level, then
\begin{equation}\label{eq:lower-side-count}
 s,t\ge d/16,\qquad\sqrt{st}\ge d/4.
\end{equation}
Thus the order $r^2\rho_0$ in the uniform fixed-distortion model theorem is necessary. The construction itself has a completely isometric realization with both sides at most $9d$.
\end{theorem}

\begin{lemma}[Two properties of one unitary tuple]\label{lem:unitary-input}
There is a universal $K$ such that, for every sufficiently large fixed $r$ and all sufficiently large $d$, one can choose unitaries $U_1,\ldots,U_r\in M_d$ for which
\begin{equation}\label{eq:unitary-properties}
 \Big\|\sum_i c_iU_i\Big\|\le3\|c\|_2,
 \qquad
 \Big\|r^{-1}\sum_i\overline U_i\otimes U_i-P_d\Big\|\le K/\sqrt r.
\end{equation}
Here $P_d$ projects onto $\Omega_d=d^{-1/2}\sum_je_j\otimes e_j$.
\end{lemma}
\begin{proof}
Use independent Haar unitary matrices. Strong asymptotic freeness~\cite[Theorem~1.4]{CollinsMale}, together with the free-group length-one norm bound recorded in their equation~(2.5), gives the first estimate on a finite net of the coefficient sphere for all large $d$ almost surely. A sufficiently fine fixed net extends it to every complex $c$, with constant three. The second estimate holds almost surely along the same sequence by~\cite[Theorem~4.2, equation~(4.5)]{PisierExpanders}. Intersect the two probability-one events.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp-lower}]\label{proof:sharp-lower}
Choose a finite $1/2$-net of the complex unit sphere and close it under coordinate permutations and independent sign changes. Its vectors $u_1,\ldots,u_N$ satisfy
\[
 \sum_ju_ju_j^*=(N/r)I_r,\qquad
 \max_j|\langle u_j,c\rangle|\ge(7/8)\|c\|_2.
\]
Put $D_i=\diag(\overline{(u_j)_i})_{j=1}^N$, fix $\delta=1/24$, and define
\begin{equation}\label{eq:expander-source}
 A_i=\delta D_i\oplus U_i/r,\qquad A(c)=\sum_i c_iA_i.
\end{equation}
When $r\ge24/(7\delta)$, the diagonal block determines the scalar norm, so
\[
 (7\delta/8)\|c\|_2\le\|A(c)\|\le\delta\|c\|_2,
 \quad
 \|A(c)\|_\HS^2=\delta^2(N/r)\|c\|_2^2+r^{-2}\Big\|\sum_i c_iU_i\Big\|_\HS^2.
\]
The upper bound in~\eqref{eq:unitary-properties} bounds the last squared norm by $9d\|c\|_2^2$. If $d\ge\delta^2Nr$, then $\rho(E)\le C d/r^2$. Taking $c=e_i$ gives $\rho(E)\ge d/(\delta^2r^2)$.

The amplified element
\[
 \mathsf X=\sum_i\overline U_i\otimes A_i
\]
has norm one: its diagonal block has norm at most $3\delta$, while its other block is $P_d+R$, with $\|R\|\le K/\sqrt r$, and fixes $\Omega_d$. The latter block is an average of unitaries, so its norm is one.

The contractive factorization theorem~\cite[Theorem~13.3]{PisierGrothendieck} extends $T$ from $E\subset\C^N\oplus M_d$ in the form
$T(a)=V^*\pi(a)W$, with $V,W$ contractions and $\pi$ a representation. On the $M_d$ summand, $\pi(a)=a\otimes I_L$. Let $V_d,W_d$ be the corresponding components, and define $J\ell=\Omega_d\otimes\ell$. For
\[
 F_V=(I_d\otimes V_d^*)J,\qquad F_W=(I_d\otimes W_d^*)J,
\]
partial trace gives
\begin{equation}\label{eq:max-entangled-compression}
 \|F_V\|^2\le\min\{1,s/d\},\qquad
 \|F_W\|^2\le\min\{1,t/d\}.
\end{equation}
For example, $F_V^*F_V=d^{-1}\tr_{\C^d}(V_dV_d^*)$ has norm at most $d^{-1}\tr(V_d^*V_d)\le s/d$, and contraction gives the other bound. Therefore
\[
 \|T^{(d)}\mathsf X\|
 \le3\delta+K/\sqrt r+\min(1,\sqrt{s/d})\min(1,\sqrt{t/d}).
\]
Choose $r$ so the first two terms total at most $1/4$. The assumed lower bound forces the product to be at least $1/4$, proving~\eqref{eq:lower-side-count}.

The source occupies sides $N+d\le9d$ after increasing the lower threshold for $d$. Its canonical realization is finite and has size at most the source. Applying~\eqref{eq:intrinsic-model} to that realization with $\varepsilon=1/2$, followed by~\eqref{eq:lower-side-count}, yields $\rho_0\ge c d/r^2$. The other canonical inequality is Theorem~\ref{thm:trace-cone}. This proves~\eqref{eq:lower-stable-rank}.
\end{proof}

The use of $\rho_0$ in the lower bound follows from the upper theorem and the norm obstruction, so it requires no separate identification of the boundary components of~\eqref{eq:expander-source}. For a fixed lower bound $1-\varepsilon>0$, the same proof uses $\delta=(1-\varepsilon)/12$ and sufficiently large $r$, giving $s,t\ge(1-\varepsilon)^2d/4$. Realification gives real examples at real dimension $2r$, with universal changes in constants: the real block representation of a complex amplification preserves its norm, so complexification preserves both amplified inequalities of any proposed real model. Restricting to the original complex summand gives the lower bound just proved.

\begin{corollary}[Selfadjoint subspaces]\label{cor:selfadjoint-model-lower}
The same uniform lower order holds for finite-dimensional complex subspaces closed under adjoints.
\end{corollary}
\begin{proof}
For the preceding $E$, form
\[
 \mathcal S(E)=\left\{\begin{pmatrix}0&A\\B^*&0\end{pmatrix}:A,B\in E\right\}.
\]
Its dimension is $2r$, its operator norm is $\max(\|A\|,\|B\|)$, and its squared Hilbert--Schmidt norm is $\|A\|_\HS^2+\|B\|_\HS^2$. Hence $\rho(\mathcal S(E))=2\rho(E)$. The upper-right corner embeds $E$ completely isometrically, so every model of $\mathcal S(E)$ has the same side lower bound. No unit is required in this construction.
\end{proof}

\section{When a finite model preserves every norm}
\label{sec:finite}
Write the canonical decomposition as in~\eqref{eq:canonical-envelope}.
\begin{theorem}[Finite complete realizations and their smallest sides]\label{thm:finite-criterion}
The space $E$ has a finite completely isometric realization if and only if every canonical block has finite sides. In that case, put
\[
 s_0=\sum_\alpha\dim K_\alpha,\qquad t_0=\sum_\alpha\dim H_\alpha.
\]
Every completely isometric realization in $M_{s,t}$ has $s\ge s_0$ and $t\ge t_0$, and $j$ attains both minima. For every prescribed $h=h_0+b\succeq h_0$, a realization preserving $h$ has sides at most
\begin{equation}\label{eq:finite-form-sides}
 s_0+k(1+\eta),\qquad t_0+k(1+\eta),
\end{equation}
with $k,\eta$ as in Theorem~\ref{thm:trace-cone}. If every block side is at most $q$, these bounds are at most $(q+2)r\rho(h)$.
\end{theorem}
\begin{proof}
A finite realization generates a finite-dimensional TRO, whose quotient onto the envelope is finite-dimensional. Conversely finite canonical sides give the model $j$. The reducing decomposition in Theorem~\ref{thm:canonical} requires one copy of every canonical domain and range, which proves the separate side minima. The finite diagonal completion proves~\eqref{eq:finite-form-sides}. Finally use $N\le r\rho_0\le r\rho(h)$, $k\le r$, $\eta\le\rho(h)$ and $\rho(h)\ge1$.
\end{proof}

\begin{proposition}[A finite level and a finite recovery procedure]\label{prop:finite-test}
Suppose the largest canonical block side is $q<\infty$. If a complete contraction $T:E\to F$ satisfies $\|T^{(q)}X\|\ge c\|X\|$, then it satisfies this lower bound at every level. From a finite matrix source, the canonical tuple and the trace cone can be recovered by finite linear algebra and semidefinite feasibility. Algebraic source entries permit a real algebraic decision procedure including boundary cases.
\end{proposition}
\begin{proof}
Compose $T^{-1}:T(E)\to E$ with a canonical coordinate $E\to M_{a,b}$. Its complete norm is attained at level $\max(a,b)$: compress two vectors testing an amplified matrix coefficient to their Schmidt supports, of dimensions at most $a$ and $b$, and pad the resulting rectangular coefficient matrix with zeros. Thus the level-$q$ estimate bounds each coordinate inverse by $c^{-1}$, proving the first claim.

For recovery, close the finite coefficient span under $xy^*z$, and decompose its finite linking algebra into simple components. Keep one representation copy of each component. A component $\alpha$ can be deleted precisely when the map from all other coordinates to that coordinate is well defined and completely contractive. Well-definedness is a linear-dependence test. For the other test use the Paulsen operator system:
\[
 \begin{pmatrix}\lambda I_u&x\\y^*&\mu I_v\end{pmatrix}
 \longmapsto
 \begin{pmatrix}\lambda I_a&\phi(x)\\\phi(y)^*&\mu I_b\end{pmatrix}.
\]
Complete contractivity of $\phi$ is equivalent to complete positivity of this unital map. By completely positive extension, it is equivalent to a positive Choi matrix satisfying finitely many linear interpolation constraints; see~\cite[Section~2.1]{FHL}. Delete removable components until none remains. Any nonzero kernel of the quotient onto the envelope would contain a whole component, which would then be removable. Hence the remaining tuple is canonical. Algebraic feasibility, including non-strict inequalities, can be decided over the real closed field of algebraic numbers. This argument asserts finite recoverability without a polynomial bound on bit complexity.
\end{proof}

\begin{corollary}[The limit of increasing accuracy]\label{cor:accuracy-limit}
There are complete contractions with lower complete bound tending to one and one uniformly bounded target side if and only if the envelope is finite-dimensional. The statement remains true when all maps must preserve a fixed admissible trace form.
\end{corollary}
\begin{proof}
A bounded domain side $t$ lets one compress all ranges into the span of the images of $r$ basis vectors, of dimension at most $rt$. This preserves all norms and trace forms. The adjoint argument treats a bounded range side. Pad both sides to fixed sizes and take a convergent subsequence of the images of a basis. The limit is a complete isometry because each fixed-level norm inequality passes to the limit. Its trace form also passes to the limit when prescribed. Theorem~\ref{thm:finite-criterion} proves necessity and gives sufficiency.
\end{proof}

\section{Gaussian small balls from the whole variance spectrum}
\label{sec:spectral-gaussian}
The infinite-band estimate applies to finite families of compact operators, with no finite Schatten moment assumption. Its finite-band version also applies to bounded operator families. We first state the finite-dimensional analytic input, with its trace refinement proved in Appendix~\ref{app:trace-small-ball}.

\begin{lemma}[Trace-sensitive Gaussian estimate]\label{lem:trace-small-ball}
Let $B_i$ be real symmetric matrices, $W=\sum_iB_i^2\preceq I$, and $g_i$ independent standard Gaussians. For $u\ge10$,
\begin{equation}\label{eq:trace-small-ball}
 -\log\mathbb P\left\{\left\|\sum_i g_iB_i\right\|\le u\right\}
 \le(\tr W)e^{-u^2/10}.
\end{equation}
For complex Hermitian matrices the right side can be multiplied by two. For rectangular matrices with both variance blocks at most $I$ and common variance trace at most $v$, it can be replaced by $4v e^{-u^2/10}$.
\end{lemma}

Let $D_1,\ldots,D_N$ be compact selfadjoint operators, set
$X=\sum_i g_iD_i$, and suppose $W=\sum_iD_i^2\preceq I$. Define the spectral projections
\begin{equation}\label{eq:variance-bands}
 R_0=I,\quad R_\ell=\ind_{[0,2^{-\ell})}(W)\ (\ell\ge1),\quad
 P_\ell=R_\ell-R_{\ell+1},\quad r_\ell=\rank P_\ell.
\end{equation}
Every $r_\ell$ is finite. Empty bands contribute nothing to the sums below.

\begin{theorem}[Variance spectrum and a finite coefficient remainder]\label{thm:spectral-small-ball}
For $u_\ell\ge10$,
\begin{equation}\label{eq:spectral-small-ball}
 \mathbb P\left\{\|X\|\le2\sum_{\ell\ge0}2^{-\ell/2}u_\ell\right\}
 \ge\exp\left[-4\sum_{\ell\ge0}r_\ell e^{-u_\ell^2/10}\right].
\end{equation}
For $p,s\ge1$, this implies
\begin{equation}\label{eq:power-small-ball}
 -\log\mathbb P\{\|X\|\le Cs\sqrt p\}
 \le e^{-ps^2}\tr W^p.
\end{equation}
Infinite values on the right are permitted.

Let $n\ge1$ bound the real rank of the coefficient family. For $h\ge1$, define
\begin{align}
 b_h(W)&=\inf\left\{2\sum_{\ell\ge0}2^{-\ell/2}u_\ell:
 u_\ell\ge10,\quad4\sum_{\ell\ge0}r_\ell e^{-u_\ell^2/10}\le h\right\},
 \label{eq:full-radius}\\
 c_h(W;n)&=\inf_{L\ge0}\inf\left\{
 2\sum_{\ell<L}2^{-\ell/2}u_\ell+8\sqrt{n2^{-L}}:
 u_\ell\ge10,\quad4\sum_{\ell<L}r_\ell e^{-u_\ell^2/10}\le h/2
 \right\},\label{eq:finite-radius}\\
 \widehat b_h(W;n)&=\min\{b_h(W),c_h(W;n)\}\le8\sqrt n.
 \label{eq:combined-radius}
\end{align}
The infimum in~\eqref{eq:finite-radius} uses nonnegative integers $L$. For every $R>\widehat b_h(W;n)$ and $s\ge1$,
\begin{equation}\label{eq:all-dilations}
 -\log\mathbb P\{\|X\|\le sR\}\le h e^{-10(s^2-1)}.
\end{equation}
If $1\le h\le d$, then
\begin{equation}\label{eq:budget-scaling}
 \widehat b_h(W;n)\le
 \sqrt{1+\tfrac1{10}\log(d/h)}\,\widehat b_d(W;n).
\end{equation}
The function is increasing in the coefficient-rank bound $n$. For an arbitrary finite family of bounded selfadjoint operators with $W\preceq I$, the conclusions involving $c_h$ remain valid when the infimum uses only $L$ for which all charged bands have finite rank. The choice $L=0$ is always allowed.
\end{theorem}

\begin{proof}\label{proof:spectral-small-ball}
Put $X_\ell=R_\ell X R_\ell$ and $C_\ell=P_\ell X R_\ell$. The identity
\begin{equation}\label{eq:spectral-telescope}
 X_\ell-X_{\ell+1}=C_\ell+R_{\ell+1}XP_\ell,
 \qquad\|X_\ell-X_{\ell+1}\|\le2\|C_\ell\|
\end{equation}
separates the variance scales. For $E_{i,\ell}=P_\ell D_iR_\ell$,
\[
 \sum_iE_{i,\ell}E_{i,\ell}^*\preceq2^{-\ell}P_\ell,
 \qquad
 \sum_iE_{i,\ell}^*E_{i,\ell}\preceq2^{-\ell}R_\ell.
\]
Both traces are finite and equal, with common value at most $2^{-\ell}r_\ell$. The range of the finitely many $E_{i,\ell}$ and the span of the ranges of their adjoints are finite-dimensional. Lemma~\ref{lem:trace-small-ball}, after rescaling, therefore gives
\[
 -\log\mathbb P\{\|C_\ell\|\le2^{-\ell/2}u_\ell\}
 \le4r_\ell e^{-u_\ell^2/10}.
\]
These are symmetric convex events in the same Gaussian coefficient space. Royen's Gaussian correlation inequality~\cite{Royen} bounds their intersection probability by the product, first for finitely many bands and then by a decreasing limit. The projections $R_\ell$ tend strongly to $R_\infty=\ind_{\{0\}}(W)$, and $D_iR_\infty=R_\infty D_i=0$. Compactness gives $\|R_\ell D_iR_\ell\|\to0$. Thus~\eqref{eq:spectral-telescope} sums to~\eqref{eq:spectral-small-ball}.

Choose $u_\ell=10s\sqrt{p(\ell+1)}$. Its radius is at most $Cs\sqrt p$, whereas
\[
 \tr W^p\ge\sum_\ell r_\ell2^{-p(\ell+1)},\qquad
 4e^{-10ps^2(\ell+1)}\le e^{-ps^2}2^{-p(\ell+1)}.
\]
This proves~\eqref{eq:power-small-ball}.

For the finite remainder, rotate the Gaussian coordinates so that at most $n$ coefficients are nonzero. Row--column Cauchy--Schwarz gives
\begin{equation}\label{eq:coefficient-remainder}
 \|R_LXR_L\|\le2^{-L/2}\|g\|_2,
 \qquad g\in\R^n,
\end{equation}
because $\sum_i(R_LD_iR_L)^2\preceq2^{-L}R_L$. Intersect the first $L$ band events with $\|g\|_2\le8\sqrt n$. For $s\ge1$,
\[
 \mathbb P\{\|g\|_2>8s\sqrt n\}
 \le2^{n/2}e^{-16ns^2}\le e^{-15ns^2}.
\]
The negative logarithm of the ball probability is at most
$2e^{-15ns^2}\le(h/2)e^{-10(s^2-1)}$.
Dilating each band event by $s$ reduces its logarithmic cost by at least $e^{-10(s^2-1)}$, since $u_\ell\ge10$. Gaussian correlation and the finite telescoping identity prove~\eqref{eq:all-dilations} for~\eqref{eq:finite-radius}. The infinite-band formula follows in the same way. Approximate infima give the stated strict-radius assertion.

For~\eqref{eq:budget-scaling}, multiply every chosen $u_\ell$ by $\sqrt{1+\log(d/h)/10}$. The cost falls by at least $h/d$. The unchanged coefficient remainder is bounded by its dilation. Monotonicity in $n$ follows directly from the definition. The finite telescoping identity and the bound~\eqref{eq:coefficient-remainder} require only boundedness. They prove the last assertion whenever the charged bands are finite.
\end{proof}

For rectangular compact coefficients $A_i$, apply the theorem to
\begin{equation}\label{eq:rectangular-variance}
 D_i=\begin{pmatrix}0&A_i\\A_i^*&0\end{pmatrix},\qquad
 W=\diag\left(\sum_iA_iA_i^*,\sum_iA_i^*A_i\right).
\end{equation}
The operator event is unchanged. The two variance blocks have equal first trace when finite; higher traces need not be equal. The profile retains both spectra.

One convenient consequence of~\eqref{eq:power-small-ball} is
\begin{equation}\label{eq:moment-radius}
 b_h(W)\le C\sqrt{p+\log_+(\tr W^p/h)}\qquad(p\ge1).
\end{equation}
For example, one variance eigenvalue equal to one and $k$ eigenvalues equal to $\delta$ have bounded radius at fixed probability cost when $k\delta^2$ is bounded. Their first trace may tend to infinity. Formula~\eqref{eq:finite-radius} still applies when every positive power has infinite trace.

\section{Every subquotient inherits the spectral volume bounds}
\label{sec:volume}
For a symmetric convex body $K\subset\R^n$, let $E_K^{\rm out}$ and $E_K^{\rm in}$ be its minimum-volume containing and maximum-volume contained ellipsoids. Set
\[
 \ovr(K)=\left(\frac{|E_K^{\rm out}|}{|K|}\right)^{1/n},\qquad
 \vr(K)=\left(\frac{|K|}{|E_K^{\rm in}|}\right)^{1/n}.
\]
A Banach subquotient is a quotient of a subspace, with the inherited and quotient norms. All subquotients below are real; a complex source is regarded as its underlying real normed space.

\begin{theorem}[Canonical spectral control of all subquotients]\label{thm:canonical-volume}
Let $X$ be an $n$-dimensional Banach subquotient of $E$. Then
\begin{equation}\label{eq:moment-volume}
 \vr(B_{X^*})\le\ovr(B_X)
 \le C\sqrt{\min\left\{n,\ \inf_{p\ge1}
       \bigl[p+\log_+(\Theta_p(E)/n)\bigr]\right\}}.
\end{equation}
In particular, when $\rho_0(E)<\infty$,
\begin{equation}\label{eq:intrinsic-volume}
 \ovr(B_X)\le C\sqrt{\min\{n,\,1+\log(1+\rho_0(E)/n)\}}.
\end{equation}
A stronger bound uses only finitely many lifted contacts. Put $B_X$ in L\"owner position and choose $m\le4n$ contact points $u_i$ and weights $w_i$ with
\begin{equation}\label{eq:sparse-contacts}
 I_n\preceq\sum_iw_iu_iu_i^{\mathsf T}\preceq9I_n,
 \qquad\sum_iw_i\le9n.
\end{equation}
Lift $u_i$ individually to unit vectors $a_i$ in the source subspace, set $U_i=\sqrt{w_i/(9n)}\,j(a_i)$, and form $W_U$ as in~\eqref{eq:rectangular-variance}. If $t\le4n$ bounds their real coefficient rank, then
\begin{equation}\label{eq:full-spectral-volume}
 \boxed{\ovr(B_X)\le C\min\{\sqrt n,\widehat b_n(W_U;t)\}.}
\end{equation}
The right side may be minimized over all such contacts and lifts. Formula~\eqref{eq:full-spectral-volume} applies to every compact source, even when all $\Theta_p(E)$ are infinite.
\end{theorem}

\begin{proof}\label{proof:canonical-volume}
John's decomposition of the polar, followed by Batson--Spielman--Srivastava sparsification~\cite[Theorem~3.1]{BSS}, gives~\eqref{eq:sparse-contacts}, with $n\le m\le4n$. Unit contact lifts exist because the source is finite-dimensional. No linear right inverse is chosen.

The two variance operators of $(U_i)$ are at most $I$. If $R>\widehat b_n(W_U;t)$, Theorem~\ref{thm:spectral-small-ball} gives
\[
 \mathbb P\left\{\left\|\sum_i\sqrt{w_i}g_i j(a_i)\right\|
              \le3\sqrt nR\right\}\ge e^{-n}.
\]
Projection to $X$ sends this Gaussian to $Z=\sum_i\sqrt{w_i}g_iu_i\sim N(0,S)$ with $S\succeq I$. Anderson's inequality~\cite{Anderson} implies
$\gamma_n(3\sqrt nR B_X)\ge\mathbb P\{Z\in3\sqrt nR B_X\}\ge e^{-n}$.
Since the Gaussian density is at most $(2\pi)^{-n/2}$,
\[
 |B_X|^{1/n}\ge\frac{\sqrt{2\pi}}{3e\sqrt nR},\qquad
 |B_2^n|^{1/n}\le\sqrt{2\pi e/n}.
\]
This proves~\eqref{eq:full-spectral-volume}, after taking $R$ down to the profile and including John's universal bound $\sqrt n$.

Convexity of the Schatten-power trace and $\sum_iw_i/(9n)\le1$ give
\[
 \tr W_U^p\le2\Theta_p(E).
\]
Use~\eqref{eq:power-small-ball} with
$s^2=1+p^{-1}\log_+(2\Theta_p(E)/n)$ to obtain~\eqref{eq:moment-volume}. Its $p=1$ case gives~\eqref{eq:intrinsic-volume}. Finally the symmetric Blaschke--Santal\'o inequality gives $\vr(B_{X^*})\le\ovr(B_X)$.
\end{proof}

For the full block space $E=\bigoplus_j{}_{\!\infty}M_{a_j,b_j}$, the canonical trace parameter is $\rho_0(E)=\sum_j\min(a_j,b_j)$. Thus~\eqref{eq:intrinsic-volume} uses the same shorter-side budget as the rectangular trace-class quotient theorem. For a smaller operator space, the canonical representation removes redundant blocks and multiplicities before the volume bound is applied.

\section{Amplification, direct sums and tensor products}
\label{sec:stability}
\begin{proposition}[Stability of the canonical trace]\label{prop:stability}
Suppose $\rho_0(E)<\infty$ and $\dim_\C E=r$. Then
\begin{align}
 h_{0,M_m(E)}(X,Y)&=\sum_{a,b=1}^m h_0(x_{ab},y_{ab}),\label{eq:amplified-form}\\
 m\rho_0(E)&\le\rho_0(M_m(E))
       \le\min(m^2,mr)\rho_0(E).\label{eq:amplified-rho}
\end{align}
For another such space $F$ of dimension $u$,
\begin{align}
 h_{0,E\oplus_\infty F}&=h_{0,E}\oplus h_{0,F},\qquad
 \rho_0(E\oplus_\infty F)=\rho_0(E)+\rho_0(F),\label{eq:direct-sum}\\
 h_{0,E\otimes_{\min}F}&\preceq h_{0,E}\otimes h_{0,F},\qquad
 \rho_0(E\otimes_{\min}F)\le\min(r,u)\rho_0(E)\rho_0(F).
 \label{eq:tensor-bound}
\end{align}
\end{proposition}
\begin{proof}
Matrix units show that $M_m(j(E))$ generates $M_m(\Te(E))$. Each canonical component is necessary at some finite matrix level. Pad its witnessing matrix with zeros to a level divisible by $m$. It still prevents deletion when viewed as a matrix over $M_m(E)$. Thus no envelope ideal is lost under amplification, and its canonical model is $j^{(m)}$. This proves~\eqref{eq:amplified-form}.

Testing $I_m\otimes x$ gives the lower bound in~\eqref{eq:amplified-rho}. For the upper bounds, each block of $X$ has norm at most $\|X\|$, so its trace form is at most $\rho_0\|X\|^2$. Summing gives $m^2\rho_0$. Alternatively use an $h_0$-orthonormal basis $(e_i)$ and write $X=\sum_iX_i\otimes j(e_i)$. Each coordinate functional has norm at most $\sqrt{\rho_0}$, so
\[
 \|X\|_\HS^2=\sum_i\|X_i\|_\HS^2
 \le m\sum_i\|X_i\|^2\le mr\rho_0\|X\|^2.
\]
The canonical direct sums retain their separate generating components. Their trace forms add, and the unit ball of the maximum norm is a product, proving~\eqref{eq:direct-sum}.

The tensor product of the canonical compact realizations is a compact complete realization for the spatial tensor norm. The least-form property proves the form inequality in~\eqref{eq:tensor-bound}. Write $X=\sum_i e_i\otimes y_i$ in an $h_0$-orthonormal basis of $E$. Scalar slice maps and~\eqref{eq:scalar-cb} give $\|y_i\|\le\sqrt{\rho_0(E)}\|X\|$. Hence the tensor trace form is at most $r\rho_0(E)\rho_0(F)\|X\|^2$. Interchange the factors to obtain the smaller dimension.
\end{proof}

Combining the proposition with Theorem~\ref{thm:canonical-volume} gives every real $n$-dimensional subquotient $X$ of $M_m(E)$ the bound
\begin{equation}\label{eq:amplified-volume}
 \ovr(B_X)\le C\sqrt{\min\left\{n,
 1+\log\left(1+\frac{\min(m^2,mr)\rho_0(E)}n\right)\right\}}.
\end{equation}
The full real dimension is $2m^2r$, so
\begin{equation}\label{eq:full-amplified-volume}
 \ovr(B_{M_m(E)})\le
 C\sqrt{1+\log\left(1+\frac{\rho_0(E)}{\max(r,m)}\right)}.
\end{equation}
In particular all full amplifications with $m\ge\rho_0(E)$ have a universal outer volume-ratio bound. This conclusion permits infinite-dimensional canonical blocks.

\section{Martingale type from the same spectral data}
\label{sec:type}
The martingale type-$2$ constant $M_2(E)$ is the least $M$ for which every finite square-integrable $E$-valued martingale difference sequence satisfies
\[
 \E\left\|\sum_jd_j\right\|^2\le M^2\sum_j\E\|d_j\|^2.
\]
Here the norm on $E$ is its operator norm, regarded as a real Banach norm.

\begin{proposition}[Canonical moments and martingale type]\label{prop:martingale-type}
For every $p\ge1$,
\begin{equation}\label{eq:moment-type}
 M_2(E)\le\sqrt{2p-1}\,\Theta_p(E)^{1/(2p)}.
\end{equation}
If a finite model from Theorem~\ref{thm:spectral-model} has smaller side $k_\varepsilon=\min(s,t)$, then
\begin{equation}\label{eq:model-type}
 M_2(E)\le\frac1{1-\varepsilon}
 \inf_{p\ge1}\sqrt{2p-1}\,k_\varepsilon^{1/(2p)}
 \le\frac C{1-\varepsilon}\sqrt{\log(1+k_\varepsilon)}.
\end{equation}
\end{proposition}
\begin{proof}
The Ball--Carlen--Lieb smoothness inequality~\cite{BCL} for $q\ge2$ is
\[
 \|A+B\|_{S_q}^2\le\|A\|_{S_q}^2+
       D(\|\cdot\|_{S_q}^2)_A[B]+(q-1)\|B\|_{S_q}^2.
\]
The conditional expectation of the derivative term vanishes for a martingale difference. Iteration gives martingale type constant $\sqrt{q-1}$ in $S_q$. Now
$\|x\|\le\|j(x)\|_{S_{2p}}\le\Theta_p^{1/(2p)}\|x\|$, proving~\eqref{eq:moment-type}. Apply the same argument to the finite model, using
$\|T_0x\|\le\|T_0x\|_{S_{2p}}\le k_\varepsilon^{1/(2p)}\|T_0x\|$ and~\eqref{eq:complete-model}. Choosing $p$ comparable to $\log(1+k_\varepsilon)$ proves the last inequality.
\end{proof}

Thus one spectral model controls every adapted mean-zero sum in the operator norm. The same realization already gives the volume bounds and preserves all amplified operator norms. A prescribed Hilbert--Schmidt form is retained through the independent diagonal correction in~\eqref{eq:prescribed-model}.

\section{Completely positive extensions preserving a finite source}
\label{CMR-sec:source-corner}

A finite positive operator-valued measure retains information beyond the
matrix norms of its coordinate tuple. Let $V$ be a finite set, let
$s:V\to\R^d$, and fix positive matrices $E_v\in M_r$ with
$\sum_vE_v=I_r$. They define the unital completely positive map
$\Psi(f)=\sum_vf(v)E_v$ on every function on $V$.
Let $U:\C^r\to\C^{r+q}$ be the first coordinate inclusion.
For prescribed selfadjoint matrices
\[
 A_j=\begin{pmatrix}M_j&B_j\\B_j^*&D_j\end{pmatrix},
 \qquad M_j=\sum_vs_j(v)E_v,
\]
we ask for one unital completely positive map $\Phi:C(V)\to M_{r+q}$ with
\begin{equation}\label{CMR-eq:source-corner}
 U^*\Phi(f)U=\Psi(f)\quad(f\in C(V)),\qquad
 \Phi(s_j)=A_j\quad(1\le j\le d).
\end{equation}
Thus the original image of every source function is retained in one
prescribed corner. Specifying the normalized traces of the effects is a
different constraint. Labels with zero original effect may be excluded
from $V$ when their effects must stay zero on the entire larger space.

\begin{theorem}[Residual criterion and additional dilation dimension]
\label{CMR-thm:corner-criterion}
The extension~\eqref{CMR-eq:source-corner} exists if and only if there are
$L_v\in M_{r,q}$ such that
\begin{equation}\label{CMR-eq:corner-cross}
 \operatorname{ran}L_v\subseteq\operatorname{ran}E_v,\qquad
 \sum_vL_v=0,\qquad \sum_vs_j(v)L_v=B_j,
\end{equation}
and, with the Moore--Penrose inverse denoted by a dagger,
\begin{equation}\label{CMR-eq:corner-residual}
 K_v=L_v^*E_v^\dagger L_v,\qquad
 Q_0=I_q-\sum_vK_v,\qquad Q_j=D_j-\sum_vs_j(v)K_v,
\end{equation}
the following condition holds: for all Hermitian $q\times q$ matrices
$T_0,\ldots,T_d$,
\begin{equation}\label{CMR-eq:corner-dual}
 \left[T_0+\sum_js_j(v)T_j\succeq0\quad(v\in V)\right]
 \ \Longrightarrow\
 \tr(T_0Q_0)+\sum_j\tr(T_jQ_j)\ge0.
\end{equation}
Tests of size $q$, the dimension added to the original corner, suffice.
Whenever an extension exists, it has a Naimark dilation of dimension at most
\begin{equation}\label{CMR-eq:corner-dimension}
 \sum_v\rank E_v+(d+1)q^2.
\end{equation}
The affine dimension of $s(V)$ may replace $d$.
\end{theorem}

\begin{proof}\label{CMR-proof:corner-criterion}
A positive block matrix with upper-left block $E_v$ has precisely the form
\begin{equation}\label{CMR-eq:corner-effects}
 F_v=\begin{pmatrix}E_v&L_v\\
 L_v^*&L_v^*E_v^\dagger L_v+R_v\end{pmatrix},
 \qquad R_v\succeq0,
\end{equation}
where $\operatorname{ran}L_v\subseteq\operatorname{ran}E_v$.
Positivity forces this range inclusion, and completing the square on
$\operatorname{ran}E_v$ proves the assertion, including singular effects.
The equations $\sum_vF_v=I$ and $\sum_vs_j(v)F_v=A_j$ are equivalent to
\eqref{CMR-eq:corner-cross} and
\begin{equation}\label{CMR-eq:residual-moments}
 \sum_vR_v=Q_0,\qquad \sum_vs_j(v)R_v=Q_j,\qquad R_v\succeq0.
\end{equation}
The image cone in~\eqref{CMR-eq:residual-moments} is closed: convergence
of its zeroth coordinate bounds every $\tr R_v$, so every convergent
image sequence has a componentwise convergent subsequence of preimages.
Finite-dimensional separation identifies its dual cone as the pencils
on the left of~\eqref{CMR-eq:corner-dual}. This proves the exact criterion
without a strict-feasibility assumption. The resulting effects define
$\Phi(f)=\sum_vf(v)F_v$ and preserve every source function in the corner.

Fix feasible $L_v$ and take an extreme point of the compact residual
fibre~\eqref{CMR-eq:residual-moments}. Write $k_v=\rank R_v$.
The real space of Hermitian perturbations supported on the effect
ranges has dimension $\sum_vk_v^2$. If this exceeds $(d+1)q^2$, there
is a nonzero such perturbation preserving all residual moments.
Both sufficiently small signs preserve positivity, contradicting
extremality. Thus
\[
 \sum_vk_v\le\sum_vk_v^2\le(d+1)q^2.
\]
The first matrix in~\eqref{CMR-eq:corner-effects}, with $R_v=0$, has
rank $\rank E_v$. Therefore $\sum_v\rank F_v$ is at most the
right side of~\eqref{CMR-eq:corner-dimension}.
The isometry $h\mapsto(F_v^{1/2}h)_v$ into
$\bigoplus_v\operatorname{ran}F_v$ is a Naimark dilation of that dimension.
\end{proof}

When $Q_0$ is invertible, the residual condition says that
$(Q_0^{-1/2}Q_jQ_0^{-1/2})_{j=1}^d$ belongs to the minimal matrix
convex set over $\operatorname{conv}s(V)$. This is the established
matrix convex hull, equivalently the set of tuples of moments of
positive operator-valued measures supported on $s(V)$; see
\cite[Section~1.2]{PSSMatrixConvex}. The formulation
\eqref{CMR-eq:residual-moments} also covers singular $Q_0$.

\subsection{The covariance cost of a prescribed law}

Suppose $E_v=p_vI_r$, where $p_v>0$, $\E_ps=0$, and
$\Gamma=\E_pss^{\mathsf T}$. Write $B=(B_1,\ldots,B_d)^{\mathsf T}$
as a block column.

\begin{proposition}[Least cross-block cost]\label{CMR-prop:corner-covariance}
The cross-block equations force $B\in\operatorname{ran}(\Gamma\otimes I_r)$.
Every extension satisfies
\begin{equation}\label{CMR-eq:corner-covariance}
 K:=B^*(\Gamma^\dagger\otimes I_r)B\preceq I_q.
\end{equation}
Among all solutions of~\eqref{CMR-eq:corner-cross}, the least matrix
$\sum_vL_v^*L_v/p_v$ is $K$, attained uniquely by
\begin{equation}\label{CMR-eq:least-cross-block}
 L_v=p_v\sum_{i,j}s_i(v)(\Gamma^\dagger)_{ij}B_j.
\end{equation}
If every third moment of $s$ vanishes, this choice has
$\sum_vs_j(v)K_v=0$. It therefore extends whenever
$(I_q-K,D_1,\ldots,D_d)$ is a feasible residual tuple.
\end{proposition}

\begin{proof}\label{CMR-proof:corner-covariance}
Project the function $v\mapsto L_v/p_v$ onto the coordinate span in
$L^2(p;M_{r,q})$, applying the Hilbert-space calculation to every
column. The normal equations give~\eqref{CMR-eq:least-cross-block}
and the asserted range condition. If $H_v$ is the orthogonal
residual, expansion gives the matrix identity
\begin{equation}\label{CMR-eq:corner-parseval}
 \sum_vL_v^*L_v/p_v
 =K+\sum_vp_vH_v^*H_v.
\end{equation}
The Schur criterion makes the left side at most $I_q$.
Equality with $K$ forces every $H_v=0$, which proves uniqueness.
The final assertion follows by expanding the cubic moment.
\end{proof}

For a centrally symmetric law, all third moments vanish. Its covariance
determines the least cross-block cost, whereas its entire support
determines the remaining matrix moment problem.

\subsection{An explicit extension retaining the uniform cube law}

For $V=\{-1,1\}^d$ and $E_s=2^{-d}I_r$, put
\begin{equation}\label{CMR-eq:cube-corner-blocks}
 A_j=\begin{pmatrix}0&B_j\\B_j^*&D_j\end{pmatrix},\qquad
 K=\sum_jB_j^*B_j,\qquad Q=I_q-K.
\end{equation}

\begin{theorem}[Uniform-cube extension]\label{CMR-thm:cube-corner}
Suppose $Q\succeq0$, every $D_j$ is supported on $\operatorname{ran}Q$,
and the selfadjoint operators
$Y_j=Q^{\dagger/2}D_jQ^{\dagger/2}$ on this range satisfy
\begin{equation}\label{CMR-eq:residual-row}
 \sum_jY_j^2\preceq I_{\operatorname{ran}Q}.
\end{equation}
Then~\eqref{CMR-eq:source-corner} has an explicit solution. Set
$L_s=\sum_js_jB_j$ and, on $\operatorname{ran}Q$, set
\begin{align}
 H_s&=2^{-d-1}\left[(I+\sum_js_jY_j)^2+
                      I-\sum_jY_j^2\right],\label{CMR-eq:row-parent}\\
 R_s&=Q^{1/2}H_sQ^{1/2}.\notag
\end{align}
The effects are
\begin{equation}\label{CMR-eq:cube-corner-effects}
 F_s=2^{-d}\begin{pmatrix}I_r&L_s\\L_s^*&L_s^*L_s\end{pmatrix}
       +\begin{pmatrix}0&0\\0&R_s\end{pmatrix}.
\end{equation}
If all $D_j=0$, the necessary condition $K\preceq I_q$ is sufficient.
If $K=I_q$, every extension necessarily has $D_j=0$ for all $j$,
and the effects in~\eqref{CMR-eq:cube-corner-effects}, with $R_s=0$,
are uniquely forced.
\end{theorem}

\begin{proof}\label{CMR-proof:cube-corner}
Both terms of~\eqref{CMR-eq:row-parent} are positive. Expanding the
square and summing the sign characters gives
$\sum_sH_s=I$ and $\sum_ss_jH_s=Y_j$.
The first term of~\eqref{CMR-eq:cube-corner-effects} is a positive
Gram matrix. Its total is $I_r\oplus K$; its off-diagonal
coordinate moments are $B_j$; and its lower-right coordinate
moments vanish by the third-moment identities of the uniform cube.
The second term has total $Q$ and moments $D_j$. This proves the unit,
moment and entire source-corner requirements.

When all $D_j=0$, take $H_s=2^{-d}I$.
If $K=I_q$, both the residual Gram term in
\eqref{CMR-eq:corner-parseval} and the residual effects in
\eqref{CMR-eq:corner-effects} have zero total. Each term is positive,
so all vanish. The remaining effects are the first term of
\eqref{CMR-eq:cube-corner-effects}, whose lower-right moments are zero.
\end{proof}

The square parent measurement~\eqref{CMR-eq:row-parent} is the
row-contraction construction retained in the programme's positive
multiplier results. The underlying joint-measurability theory and
sharp unrestricted cube dilation constant are established in
\cite[Theorem~6.7]{PSSMatrixConvex} and \cite{BluhmNechita}.
Here it acts on the residual space and leaves every original effect
unchanged in the prescribed corner.

\begin{corollary}[Uniform extension scale]
\label{CMR-cor:corner-scale}
Let $A_1,\ldots,A_d$ be selfadjoint contractions in $M_{r+q}$ with
$U^*A_jU=0$. There is one UCP extension of the uniform cube source
corner with
\[
 \Phi(s_j)=(2d)^{-1/2}A_j\qquad(1\le j\le d).
\]
No universal assertion of this form is possible at a scale
$t>d^{-1/2}$. The lower obstruction already occurs when all
the $A_j$ are identical.
\end{corollary}

\begin{proof}\label{CMR-proof:corner-scale}
Write the blocks as in~\eqref{CMR-eq:cube-corner-blocks}.
Since $A_j^2\preceq I$,
$\sum_jD_j^2\preceq dI_q-K$ and $0\preceq K\preceq dI_q$.
Put $t=(2d)^{-1/2}$ and $Q_t=I_q-t^2K\succeq I_q/2$. Then
\begin{align*}
 \sum_j(Q_t^{-1/2}tD_jQ_t^{-1/2})^2
 &\preceq2t^2Q_t^{-1/2}(\sum_jD_j^2)Q_t^{-1/2}\\
 &\preceq Q_t^{-1/2}(I_q-K/d)Q_t^{-1/2}
 \preceq I_q.
\end{align*}
Theorem~\ref{CMR-thm:cube-corner} applies.
For the lower bound take $r=q=1$ and
$A_j=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$
for every $j$. Proposition~\ref{CMR-prop:corner-covariance}
gives $dt^2\le1$. Theorem~\ref{CMR-thm:cube-corner} attains equality
for this tuple.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[anchor=west,font=\bfseries,text=Ink] at (0,3.55)
 {Preserving the source law changes the dilation scale};
 \fill[Teal!10,rounded corners] (0,.25) rectangle (6.0,3.15);
 \fill[Amber!10,rounded corners] (6.35,.25) rectangle (12.35,3.15);
 \node[Teal,font=\bfseries] at (3,2.85) {An unrestricted joint law};
 \node[Amber,font=\bfseries] at (9.35,2.85) {The prescribed uniform cube law};
 \node[align=center,text width=5.4cm] at (3,1.55)
 {$A_1=\cdots=A_d=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$\\[5pt]
 Two constant sign labels suffice\\[4pt]Scale $t=1$};
 \node[align=center,text width=5.4cm] at (9.35,1.55)
 {$U^*F_sU=2^{-d}$ for every $s$\\[5pt]
 $\displaystyle \sum_j|tB_j|^2=dt^2\le1$\\[4pt]
 Exact scale $t=d^{-1/2}$};
 \draw[-{Latex},thick,Blue] (3,.05)--(3,-.55);
 \draw[-{Latex},thick,Blue] (9.35,.05)--(9.35,-.55);
 \node[align=center,text width=12cm] at (6.15,-1.0)
 {The target operators commute in both cases.\\
 The extra factor comes from preserving every original source function.};
\end{tikzpicture}
\caption{The lower-bound tuple in Corollary~\ref{CMR-cor:corner-scale}.
The prescribed corner records the full uniform law on $2^d$ labels.
Its coordinate functions are orthonormal, so Bessel's inequality forces
the cross-block cost $dt^2$. The polynomial effects in
\eqref{CMR-eq:cube-corner-effects} attain the bound.}
\label{CMR-fig:source-corner-cost}
\end{figure}

\begin{example}[Separate observable extensions can be incompatible]
\label{CMR-ex:corner-incompatibility}
For $0<a\le1/2$, put
\[
 A_1=\begin{pmatrix}0&1/\sqrt2\\1/\sqrt2&a\end{pmatrix},\qquad
 A_2=\begin{pmatrix}0&1/\sqrt2\\1/\sqrt2&-a\end{pmatrix}.
\]
Both matrices are contractions. For each observable separately,
$F_s=(I+s_jA_j)/4$ gives a UCP extension with uniform corner $1/4$.
A common extension is impossible: $K=1$ in
Theorem~\ref{CMR-thm:cube-corner}, while $D_1=a$ and $D_2=-a$.
Keeping the cross blocks fixed and reducing $a$ by any finite positive
factor leaves the obstruction. Consequently an extension bound must
retain the Schur-complement reserve as well as the norms of the
individual observables.
\end{example}

\subsection{A covariance-dependent square construction}

The preceding scale $(2d)^{-1/2}$ and its proof are retained. A square
factorization with a different lower constant block improves the universal
scale, and allowing that block to be an operator gives a more flexible
certificate for a prescribed scalar source.

\begin{theorem}[Covariance-dependent source-preserving extension]
\label{CMR-thm:covariance-square-extension}
Let $E_v=p_vI_r$ with $p_v>0$, $\E_ps=0$ and covariance
$\Gamma=\E_pss^{\mathsf T}$. Suppose
$\E_ps_is_js_k=0$ for all $i,j,k$. Let
$A_j=\left(\begin{smallmatrix}0&B_j\\B_j^*&D_j\end{smallmatrix}\right)$,
where $D_j=D_j^*$, and assume that every $\alpha\in\ker\Gamma$ satisfies
\begin{equation}\label{CMR-eq:square-range}
 \sum_j\alpha_jB_j=0,\qquad \sum_j\alpha_jD_j=0.
\end{equation}
For $X\succ0$ in $M_q$, put
\begin{equation}\label{CMR-eq:square-costs}
 K_B=\sum_{i,j}(\Gamma^\dagger)_{ij}B_i^*B_j,
 \qquad
 K_D(X)=\sum_{i,j}(\Gamma^\dagger)_{ij}D_iX^{-1}D_j.
\end{equation}
If
\begin{equation}\label{CMR-eq:square-certificate}
 \boxed{\quad X+K_B+\tfrac14K_D(X)\preceq I_q,\quad}
\end{equation}
then an explicit UCP map satisfies~\eqref{CMR-eq:source-corner}.
For the targets $tA_j$, the corresponding sufficient condition is
$X+t^2K_B+(t^2/4)K_D(X)\preceq I_q$.
\end{theorem}

\begin{proof}\label{CMR-proof:covariance-square-extension}
Define
\begin{align}
 a(v)&=\Gamma^\dagger s(v),\qquad
 R=\begin{pmatrix}I_r&0\\0&X^{1/2}\end{pmatrix},\notag\\
 T_j&=\begin{pmatrix}0&B_j\\0&\tfrac12X^{-1/2}D_j\end{pmatrix},
 \qquad W=I_q-X-K_B-\tfrac14K_D(X).\label{CMR-eq:square-factors}
\end{align}
The effects
\begin{equation}\label{CMR-eq:covariance-square-effects}
 F_v=p_v\left[
 \left(R+\sum_ja_j(v)T_j\right)^*
 \left(R+\sum_ja_j(v)T_j\right)
 +\begin{pmatrix}0&0\\0&W\end{pmatrix}\right]
\end{equation}
are positive. Their upper-left corners are exactly $p_vI_r$, since
every $T_j$ has zero first block column. The identities
$\E_pa=0$ and $\E_paa^{\mathsf T}=\Gamma^\dagger$ give
\[
 \sum_vF_v=\diag\bigl(I_r,X+K_B+\tfrac14K_D(X)+W\bigr)=I_{r+q}.
\]
Moreover, $R^*T_j+T_j^*R=A_j$. The quadratic part of each coordinate
moment vanishes by the third-moment assumption. Thus
\[
 \sum_vs_\ell(v)F_v
 =\sum_j(\Gamma\Gamma^\dagger)_{\ell j}A_j=A_\ell,
\]
where the last equality follows from~\eqref{CMR-eq:square-range}.
These effects define the required UCP map and preserve every source
function in the specified corner. Scaling $B_j,D_j$ gives the last claim.
\end{proof}

The range conditions~\eqref{CMR-eq:square-range} are necessary for any
extension: for $\alpha\in\ker\Gamma$, the scalar function
$\sum_j\alpha_js_j$ vanishes at every source point of positive mass.
Central symmetry implies the third-moment hypothesis. If the original
source has mean $\mu$, the theorem applies to $s-\mu$ and
$A_j-\mu_jI_{r+q}$ when the centered third moments vanish.

\begin{proposition}[An operator parameter with a semidefinite test]
\label{CMR-prop:square-semidefinite-test}
Choose a real matrix $W_\Gamma\in M_{m,d}(\R)$ such that
$W_\Gamma^{\mathsf T}W_\Gamma=\Gamma^\dagger$, and let
$U_\ell=\sum_j(W_\Gamma)_{\ell j}D_j$. For $X\succ0$,
condition~\eqref{CMR-eq:square-certificate} is equivalent to
\begin{equation}\label{CMR-eq:square-lmi}
 \begin{pmatrix}
 I_q-K_B-X&U_1/2&\cdots&U_m/2\\
 U_1/2&X&&0\\
 \vdots&&\ddots&\\
 U_m/2&0&&X
 \end{pmatrix}\succeq0.
\end{equation}
For the uniform cube and $Q=I_q-K_B\succ0$, the choice $X=Q/2$
recovers the residual row condition~\eqref{CMR-eq:residual-row}.
\end{proposition}

\begin{proof}\label{CMR-proof:square-semidefinite-test}
The Schur complement of the lower block diagonal matrix gives
$I_q-K_B-X-\frac14\sum_\ell U_\ell X^{-1}U_\ell\succeq0$.
The sum equals $K_D(X)$. For the cube and $X=Q/2$, the certificate is
$\sum_jD_jQ^{-1}D_j\preceq Q$, which is equivalent to
\eqref{CMR-eq:residual-row} by conjugating with $Q^{-1/2}$.
\end{proof}

The operator certificate is sufficient; the residual criterion in
Theorem~\ref{CMR-thm:corner-criterion} remains exact when it fails.
The singular-$Q$ construction and the exact pure off-diagonal case in
Theorem~\ref{CMR-thm:cube-corner} retain their stated scope.

\begin{corollary}[Improved universal extension scale]
\label{CMR-cor:improved-corner-scale}
Every selfadjoint contraction tuple $A_1,\ldots,A_d\in M_{r+q}$ with
$U^*A_jU=0$ has one UCP extension of the uniform cube source corner with
\begin{equation}\label{CMR-eq:improved-corner-scale}
 \boxed{\quad\Phi(s_j)=\frac{\sqrt3}{2\sqrt d}A_j
 \quad(1\le j\le d).\quad}
\end{equation}
More generally, with $K=\sum_jB_j^*B_j$ and $T=\sum_jD_j^2$, an
extension at scale $t\ge0$ exists whenever
\begin{equation}\label{CMR-eq:improved-corner-budget}
 t^2(K+T)\preceq\tfrac34I_q.
\end{equation}
\end{corollary}

\begin{proof}\label{CMR-proof:improved-corner-scale}
Choose $X=I_q/4$ in Theorem~\ref{CMR-thm:covariance-square-extension}.
For explicit effects, put $B(s)=\sum_js_jB_j$ and $D(s)=\sum_js_jD_j$.
Then
\begin{equation}\label{CMR-eq:improved-cube-effects}
 F_s=2^{-d}\begin{pmatrix}
 I_r&tB(s)\\
 tB(s)^*&t^2B(s)^*B(s)+(I_q/2+tD(s))^2
                 +3I_q/4-t^2(K+T)
 \end{pmatrix}.
\end{equation}
Its Schur complement is positive by~\eqref{CMR-eq:improved-corner-budget}.
The zeroth and first sign moments are $I_{r+q}$ and $tA_j$, respectively,
and every upper-left effect is $2^{-d}I_r$. For contractions, the
lower-right corner of $A_j^2\preceq I_{r+q}$ gives
$B_j^*B_j+D_j^2\preceq I_q$. Summing yields $K+T\preceq dI_q$.
\end{proof}

The gain over Corollary~\ref{CMR-cor:corner-scale} is the factor
$\sqrt{3/2}$. The earlier row criterion can be stronger for a particular
tuple, and its pure off-diagonal specialization attains the exact scale
$d^{-1/2}$ for the identical-flip example. For $d=1$, the exact universal
scale is $1$, since the two effects $(I\pm A_1)/2$ preserve the corner.
The full individual contraction condition is
\begin{equation}\label{CMR-eq:exact-block-contraction}
 \|A_j\|\le1
 \quad\Longleftrightarrow\quad
 -(I_q-B_j^*B_j)\preceq D_j\preceq I_q-B_j^*B_j.
\end{equation}
This follows by taking the Schur complements of the upper identity
corners of $I\pm A_j$. The proof of
Corollary~\ref{CMR-cor:improved-corner-scale} uses its consequence
$B_j^*B_j+D_j^2\preceq I_q$.

\subsection{An exact two-observable obstruction}

The bound $d^{-1/2}$ in the identical-observable example is not a
universal extension scale. The following pair determines the obstruction
exactly, including its optimal effects and dilation dimension.

\begin{theorem}[Exact optimum for two involutions]
\label{CMR-thm:exact-cube-pair}
Set $a=\sqrt{5/6}$, $b=1/\sqrt6$, and
\begin{equation}\label{CMR-eq:exact-pair-targets}
 B_1=(a,b),\quad B_2=(a,-b),\quad
 D_j=I_2-B_j^*B_j,\quad
 A_j=\begin{pmatrix}0&B_j\\B_j^*&D_j\end{pmatrix}\in M_3.
\end{equation}
Both $A_j$ are selfadjoint involutions. For the uniform source on
$\{-1,1\}^2$ with scalar corner $1/4$, the tuple $(tA_1,tA_2)$ has
a common source-preserving UCP extension exactly when $0\le t\le\tau$,
where $\tau$ is the unique root in $(2/3,1/\sqrt2)$ of
\begin{equation}\label{CMR-eq:exact-pair-cubic}
 \boxed{\quad400\tau^3+1400\tau^2-119\tau-714=0.\quad}
\end{equation}
Numerically, $\tau=0.689230422363565\ldots$.
At $t=\tau$, the effects are unique and equal
\begin{equation}\label{CMR-eq:exact-pair-effects}
 F_{s_1,s_2}=\tfrac14
 [I_3+\tau(s_1A_1+s_2A_2)+s_1s_2C_\tau],
\end{equation}
where
\begin{equation}\label{CMR-eq:exact-pair-fourier}
 C_\tau=\begin{pmatrix}0&x_0&0\\x_0&y_\tau&0\\0&0&z_\tau\end{pmatrix},
 \quad x_0=\frac1{2\sqrt{30}},\quad
 y_\tau=\frac{10}{3}\tau^2-\frac{119}{120},\quad
 z_\tau=\frac53\tau-1.
\end{equation}
Their ranks, in the order $++ ,--,+-,-+$, are $2,1,2,2$.
Their smallest Naimark dilation dimension is exactly $7$.
\end{theorem}

\begin{proof}\label{CMR-proof:exact-cube-pair}
The vectors
$w_1=(1,-a,-b)^{\mathsf T}/\sqrt2$ and
$w_2=(1,-a,b)^{\mathsf T}/\sqrt2$ are unit vectors and
$A_j=I_3-2w_jw_j^*$. Hence $A_j^2=I_3$.

\smallskip\noindent\emph{Exact feasibility reduction.}
The mass, first-moment and corner equations force the Walsh expansion
\begin{equation}\label{CMR-eq:pair-walsh}
 4F_{s_1,s_2}=I_3+t(s_1A_1+s_2A_2)+s_1s_2C,
 \qquad C=C^*,\quad C_{00}=0.
\end{equation}
All targets are real. Averaging entrywise complex conjugates therefore
preserves feasibility. Put $J=\diag(1,1,-1)$, so $JA_1J=A_2$.
Averaging also under $F_{s_1,s_2}\mapsto JF_{s_2,s_1}J$ shows that
feasibility is equivalent to feasibility with
\begin{equation}\label{CMR-eq:pair-symmetric-fourier}
 C=\begin{pmatrix}0&x&0\\x&y&0\\0&0&z\end{pmatrix},
 \qquad x,y,z\in\R.
\end{equation}
For this calculation put $\alpha=a^2=5/6$ and $\beta=b^2=1/6$.
The two same-sign effects are positive exactly when
\begin{equation}\label{CMR-eq:pair-same-sign}
 y\ge4t^2\alpha+x^2-1+2t|2ax-\beta|,
 \qquad z\ge2t\alpha-1.
\end{equation}
Indeed, the Schur complements of the first entries of their $2\times2$
blocks give the first inequality, and their last diagonal entries give
the second. The opposite-sign effects are conjugate. Their Schur
complement of the first entry is
\begin{equation}\label{CMR-eq:pair-opposite-sign}
 \begin{pmatrix}
 1-y-x^2&2tb(x-a)\\
 2tb(x-a)&1-z-4t^2\beta
 \end{pmatrix}.
\end{equation}
For a fixed $x$, taking the least permitted $y,z$ in
\eqref{CMR-eq:pair-same-sign} maximizes this matrix in the positive order.
Consequently feasibility is equivalent to the existence of $x$ with
\begin{equation}\label{CMR-eq:pair-one-variable}
 u_t(x)\ge0,\qquad v_t\ge0,\qquad
 f_t(x):=u_t(x)v_t-4t^2\beta(x-a)^2\ge0,
\end{equation}
where
\begin{equation}\label{CMR-eq:pair-uv}
 u_t(x)=2-4t^2\alpha-2x^2-2t|2ax-\beta|,
 \qquad v_t=2-2t\alpha-4t^2\beta.
\end{equation}

\smallskip\noindent\emph{Maximization and the exact upper bound.}
Suppose $2/3\le t\le1/\sqrt2$. Then $v_t>0$.
The kink is $x_0=\beta/(2a)=1/(2\sqrt{30})$.
For $x\ge x_0$,
\[
 f_t'(x)=-4(v_t+2t^2\beta)x+4at(2t\beta-v_t)<0,
\]
because $2t\beta-v_t=2(t-1+t^2/3)<0$ on this interval.
For $x\le x_0$, the derivative decreases in $x$ and
\[
 f_t'(x_0-)=\frac2a
 \bigl[v_t(2\alpha t-\beta)+2t^2\beta(3\alpha-1)\bigr]>0.
\]
Thus $x_0$ uniquely maximizes $f_t$. Direct substitution gives
\begin{align}
 f_t(x_0)
 &=\left(\frac{119}{60}-\frac{10}{3}t^2\right)
   \left(2-\frac53t-\frac23t^2\right)-\frac9{20}t^2\notag\\
 &=\frac{(t-1)g(t)}{180},\qquad
 g(t)=400t^3+1400t^2-119t-714.\label{CMR-eq:pair-cubic-factor}
\end{align}
Now
\[
 g(2/3)=-1420/27<0,\qquad
 g(1/\sqrt2)=81/\sqrt2-14>0,
\]
and $g'(t)>0$ throughout this interval. This proves the existence and
uniqueness of $\tau$. For $\tau<t\le1/\sqrt2$, the maximum in
\eqref{CMR-eq:pair-cubic-factor} is negative, so no extension exists.
If an extension existed at a larger $t$, mixing its effects with $I_3/4$
would give one at $1/\sqrt2$. Hence every feasible scale is at most $\tau$.

\smallskip\noindent\emph{Attainment and uniqueness.}
Use~\eqref{CMR-eq:exact-pair-fourier}. Both nontrivial $2\times2$
determinants of the same-sign effects vanish, since $2ax_0=\beta$.
Their remaining scalar entries are $4\tau\alpha$ and $0$.
For the opposite-sign effects, the determinant in
\eqref{CMR-eq:pair-opposite-sign} vanishes by
\eqref{CMR-eq:pair-cubic-factor}, while
\[
 u_\tau(x_0)\ge19/60>0,\qquad
 v_\tau\ge\tfrac53(1-1/\sqrt2)>0.
\]
Thus every effect is positive. Expansion verifies the mass, moments and
corner. Mixing these effects with $I_3/4$ gives all $0\le t\le\tau$.

For any feasible POVM at $\tau$, first symmetrize as above. Strict
maximization forces $x=x_0$. The opposite-sign Schur matrix has positive
diagonal entries and a nonzero off-diagonal entry. Increasing either
$y$ or $z$ above its lower bound strictly decreases the diagonal product
below the squared off-diagonal entry. Hence $y=y_\tau$ and $z=z_\tau$.
The symmetrization leaves the diagonal entries of $C$ and
$\operatorname{Re}C_{01}$ unchanged. The original unsymmetrized
$F_{--}$ therefore has last diagonal entry zero. Positivity forces
its last row and column to vanish, so $C_{02}=C_{12}=0$.
Its remaining $2\times2$ determinant is
$-(\operatorname{Im}C_{01})^2$, which forces
$\operatorname{Im}C_{01}=0$. This proves uniqueness.

\smallskip\noindent\emph{Dilation dimension.}
The same-sign effects have ranks $2$ and $1$. Each opposite-sign
Schur complement has rank $1$, so its full effect has rank $2$.
The direct-sum Naimark construction therefore has dimension $7$.
Conversely, in any Naimark dilation with label projections $P_s$,
$\rank F_s\le\rank P_s$. Their sum forces dilation dimension at least $7$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[anchor=west,font=\bfseries,text=Ink] at (0,2.35)
 {The universal scale and the exact two-observable example};
 \node[anchor=west] at (0,1.85)
 {Shown interval: $0.50\le t\le0.73$};
 \fill[Teal!22] (0,.85) rectangle (5.6186,1.25);
 \fill[Amber!22] (5.6186,.85) rectangle (9.4615,1.25);
 \fill[Coral!18] (9.4615,.85) rectangle (11.5,1.25);
 \node[anchor=west,font=\footnotesize] at (.15,1.05) {Universal feasibility proved};
 \node[font=\footnotesize] at (7.54,1.05) {Universal optimum open};
 \draw[Teal,thick] (5.6186,.68)--(5.6186,1.47);
 \draw[Coral,thick] (9.4615,-.82)--(9.4615,1.47);
 \node[anchor=south,Teal] at (5.6186,1.46) {$\sqrt6/4$};
 \node[anchor=south,Coral] at (9.4615,1.46) {$\tau$};
 \draw[Ink,thin] (0,.45)--(11.5,.45);
 \foreach \x/\lab in {0/.50,2.5/.55,5/.60,7.5/.65,10/.70,11.5/.73}
 {\draw[Ink] (\x,.40)--(\x,.50);
  \node[below,font=\footnotesize] at (\x,.39) {$\lab$};}
 \fill[Teal!22] (0,-.65) rectangle (9.4615,-.25);
 \fill[Coral!18] (9.4615,-.65) rectangle (11.5,-.25);
 \node[anchor=west,font=\footnotesize] at (.15,-.45)
 {Explicit pair: feasible exactly up to $\tau$};
 \draw[Blue,thick,dashed] (10.3553,-.82)--(10.3553,1.25);
 \node[anchor=west,Blue,font=\footnotesize] at (6.0,-1.10)
 {$1/\sqrt2>\tau$: excluded by the pair};
 \node[anchor=west,font=\footnotesize] at (0,-1.65)
 {At $\tau$: one optimal POVM, effect ranks $2,1,2,2$, dilation dimension $7$.};
\end{tikzpicture}
\caption{Corollary~\ref{CMR-cor:improved-corner-scale} gives
the universal lower bound $\sqrt6/4=0.612372\ldots$ for two observables.
Theorem~\ref{CMR-thm:exact-cube-pair} gives the exact optimum
$\tau=0.689230\ldots$ for the displayed pair and therefore an upper bound
on the universal optimum. Its cubic equation and unique effects are exact. The subsequent Theorems~\ref{CMR-thm:golden-two-source} and~\ref{CMR-thm:real-three-involution-class} improve the universal interval and optimize the entire real involution class.}
\label{CMR-fig:exact-cube-pair}
\end{figure}

Let $t_d$ denote the supremum of the scales that work for every
selfadjoint contraction tuple with zero prescribed corner, allowing all
corner dimensions. The combined conclusions are
\begin{equation}\label{CMR-eq:universal-corner-bounds}
 \frac{\sqrt3}{2\sqrt d}\le t_d\le\frac1{\sqrt d},
 \qquad t_1=1,\qquad t_2\le\tau<\frac1{\sqrt2}.
\end{equation}
The universal value $t_2$ remains undetermined here. The exact value
$\tau$ is the optimum for the specified pair. These bounds concern
preservation of the entire source map in a matrix corner. A condition
on normalized traces of effects, including a prescribed-trace Clifford
classification, imposes different data. The least cross-block covariance
cost and the remaining operator-valued moments both contribute to
the extension problem, already for two involutions in dimension three.

\subsection{A universal improvement for two observables}

The square certificate can use more of the individual contraction
condition after a common involution dilation. This improves the
unrestricted two-observable scale in every complex dimension.

\begin{proposition}[Reduction to involutions]
\label{CMR-prop:source-involution-reduction}
For every number of observables $d$, the universal source-preserving
constant $t_d$ is unchanged if its definition is restricted to
selfadjoint involutions. Every obstruction of ambient dimension $n$
and source dimension $r$ has an involution obstruction of ambient
dimension $2n$ and the same source dimension.
\end{proposition}

\begin{proof}\label{CMR-proof:source-involution-reduction}
For every contraction $A_j$, the matrix
$\left(\begin{smallmatrix}A_j&(I-A_j^2)^{1/2}\\
(I-A_j^2)^{1/2}&-A_j\end{smallmatrix}\right)$ is an involution
on the common space $H\oplus H$. Its compression to the first $H$
is $A_j$, and the embedded source corner remains zero. Compressing
any feasible effects for the dilated tuple gives feasible effects
for the original tuple. The reverse universal comparison holds
because involutions are contractions.
\end{proof}

\begin{theorem}[A universal two-observable scale]
\label{CMR-thm:golden-two-source}
Let $A_1,A_2$ be selfadjoint contractions on a finite-dimensional
complex Hilbert space $H$, and let $U:E\to H$ be an isometry with
$U^*A_jU=0$. Put
\begin{equation}\label{CMR-eq:golden-two-scale}
 \gamma=\frac{\sqrt5-1}{2}.
\end{equation}
There are four effects $F_s\succeq0$, $s\in\{-1,1\}^2$, such that
\[
 \sum_sF_s=I_H,\qquad \sum_ss_jF_s=\gamma A_j,
 \qquad U^*F_sU=\tfrac14I_E.
\]
Consequently $t_2\ge\gamma=0.6180339887\ldots$.
\end{theorem}

\begin{proof}\label{CMR-proof:golden-two-source}
Set $S_j=(I-A_j^2)^{1/2}$ and form both involutions
\[
 \widehat A_j=\begin{pmatrix}A_j&S_j\\S_j&-A_j\end{pmatrix}
 \quad\hbox{on }H\oplus H.
\]
Their compressions to the first copy of $H$ are $A_j$, and their
compressions to the embedded source space $E$ vanish. Relative to
$E\oplus E^\perp$ in the enlarged space, write
\[
 \widehat A_j=\begin{pmatrix}0&B_j\\B_j^*&D_j\end{pmatrix}.
\]
Squaring gives
\[
 B_jB_j^*=I_E,\qquad K_j:=B_j^*B_j=K_j^2,\qquad
 D_jK_j=K_jD_j=0,\qquad D_j^2=I-K_j.
\]
Put $t=\gamma$, $K=K_1+K_2$, $a=t^2$, $b=t/2-t^2<0$, and
$X=aI+bK$. Since $K\preceq2I$,
\[
 X\succeq(a+2b)I=(t-t^2)I\succ0.
\]
Also $K\preceq I+K_j$, so
\[
 X\succeq(a+b)I+bK_j=\tfrac t2I+bK_j\succ0.
\]
Inverse monotonicity and $D_jK_j=0$ now imply
\[
 D_jX^{-1}D_j\preceq\frac2tD_j^2=\frac2t(I-K_j).
\]
The square certificate from
Theorem~\ref{CMR-thm:covariance-square-extension} therefore satisfies
\begin{align*}
 X+t^2K+\frac{t^2}{4}\sum_{j=1}^2D_jX^{-1}D_j
 &\preceq aI+(b+t^2)K+\tfrac t2(2I-K)\\
 &=(t^2+t)I=I.
\end{align*}
It supplies the effects on $H\oplus H$. Compressing to the first
$H$ preserves positivity, mass, both moments and every prescribed
source effect. This proves the theorem.
\end{proof}

The common dilation supplies the projection identities used above;
the original contractions need not satisfy them. The negative sign
of $b$ is also part of the proof. The corresponding formal
negative-slope ansatz in higher dimension does not give the same
improvement when its candidate changes this sign.

\subsection{The exact real three-dimensional involution class}

The preceding cubic example belongs to a one-parameter class that
contains every pair of real symmetric $3\times3$ involutions with
a zero scalar corner. Optimizing over this entire class gives an
exact algebraic upper bound on the universal problem.

\begin{theorem}[Exact optimum over the real involution class]
\label{CMR-thm:real-three-involution-class}
Let $t_{2,3}^{\mathrm{real,inv}}$ be the largest scale valid for every
pair of real symmetric $3\times3$ involutions $A_1,A_2$ with
$(A_j)_{00}=0$, preserving the scalar uniform source corner $1/4$.
The effects may be complex Hermitian. Then
\begin{equation}\label{CMR-eq:real-three-optimum}
 t_{2,3}^{\mathrm{real,inv}}=\tau_*
 =0.6892295439105397502\ldots,
\end{equation}
where $\tau_*$ is the unique root in $(6892/10000,6893/10000)$ of
\begin{equation}\label{CMR-eq:real-three-sextic}
 R(t)=32t^6+48t^5-26t^4-56t^3+4t^2+18t-1.
\end{equation}
Up to sign relabelling and a real orthogonal transformation fixing
the source, the worst pair has
\begin{equation}\label{CMR-eq:real-three-family}
 B_1=(\sqrt p,\sqrt{1-p}),\qquad
 B_2=(\sqrt p,-\sqrt{1-p}),\qquad
 D_j=I_2-B_j^{\mathsf T}B_j,
\end{equation}
at $p=p_*=0.8346387739644184206\ldots$. Precisely, $p_*$ is the
larger root of $\partial_pg(p,\tau_*)=0$, where
\begin{equation}\label{CMR-eq:real-three-cubic}
 \begin{split}
 g(p,t)={}&t(4t+1)^2p^3
 -(16t^3+16t^2+7t+1)p^2\\
 &+(7t+6)p-(t+1).
 \end{split}
\end{equation}
For this pair, the optimal POVM is unique, its effects have ranks
$2,1,2,2$, and its minimum Naimark dilation dimension is seven.
In particular,
\begin{equation}\label{CMR-eq:improved-two-interval}
 \frac{\sqrt5-1}{2}\le t_2\le\tau_*.
\end{equation}
\end{theorem}

\begin{proof}\label{CMR-proof:real-three-involution-class}
\emph{Classification and scalar feasibility.}
For a real involution $A=\left(\begin{smallmatrix}0&B\\B^{\mathsf T}&D
\end{smallmatrix}\right)$, the identities $BB^{\mathsf T}=1$,
$DB^{\mathsf T}=0$ and $D^2=I_2-B^{\mathsf T}B$ give
$D=\pm(I_2-B^{\mathsf T}B)$. Independently reversing observables is
a source-sign relabelling, so both lower blocks may have the
positive sign. The orthogonal sum and difference of the two unit
rows give~\eqref{CMR-eq:real-three-family} for some $p\in[0,1]$.

Assume first $0<p<1$, put $q=1-p$ and $a=\sqrt p$, and apply the
symmetrization in the proof of Theorem~\ref{CMR-thm:exact-cube-pair}.
The same-sign conditions and opposite-sign Schur matrix there are
algebraic in $\alpha=p$ and $\beta=q$. Their least permitted
diagonal entries reduce feasibility to
\[
 u(x)\ge0,\qquad v\ge0,\qquad
 u(x)v-4t^2q(x-a)^2\ge0,
\]
where
\[
 u(x)=2-4pt^2-2x^2-2t|2ax-q|,
 \qquad v=2(1-pt-2qt^2).
\]
Put $w=ax$, $d=1-pt-2qt^2$ and
$k=d+qt^2=(1-t)(1+qt)$. Multiplication of the determinant by $p/4$
gives the concave function
\begin{equation}\label{CMR-eq:real-three-concave}
 H(w)=pd(1-2pt^2)-dw^2-ptd|2w-q|-t^2q(w-p)^2.
\end{equation}
Its stationary points on the two pieces are
\begin{equation}\label{CMR-eq:real-three-stationary}
 w_L=\frac{pt(1+2qt)}{1+qt},\qquad
 w_R=\frac{pt(t-1+2qt^2)}{(1-t)(1+qt)}.
\end{equation}
For $0<t\le7/10$, one has $w_R<q/2$. Where its numerator is
positive, $w_R$ increases with $t$; at $t=7/10$ the required
inequality is
$791q^2-746q+210>0$, whose discriminant is $-107924$.
Where the numerator is nonpositive, the assertion is immediate.

At $t=\tau_*<7/10$, $d>0$. If $w_L\le q/2$, the maximum equals
\begin{equation}\label{CMR-eq:real-three-left-value}
 H(w_L)=\frac{pd(1-t^2)}{1+qt}>0.
\end{equation}
Otherwise the maximum occurs at the kink, with
\begin{equation}\label{CMR-eq:real-three-kink}
 4H(q/2)=(1-t)g(p,t).
\end{equation}
The inequality $d>0$ gives $w_L\le p$. Thus $p\le1/3$ lies in
the first case. For the remaining parameters it suffices to show
$g(p,\tau_*)\ge0$ for $p\ge1/3$.

\smallskip\noindent\emph{The algebraic minimum.}
Direct expansion gives
\begin{equation}\label{CMR-eq:real-three-discriminant}
 \operatorname{disc}_p g
 =-32(t+1)^2(4t+1)^2R(t).
\end{equation}
Write $I=[6892/10000,6893/10000]$ and
$P=[417/500,209/250]$. Exact rational polynomial bounds give
\begin{align}
 R(6892/10000)&>0>R(6893/10000),& R'(t)&<-6 &&(t\in I),\notag\\
 \partial_pg(417/500,t)&<-7/1000,&
 \partial_pg(209/250,t)&>3/200 &&(t\in I),\label{CMR-eq:real-three-isolation}\\
 \partial_p^2g(p,t)&>11,& \partial_tg(p,t)&<-11
 &&((p,t)\in P\times I).\notag
\end{align}
These bounds can be obtained by expanding on the indicated rational
intervals in the Bernstein basis. For a polynomial
$\sum_i a_iu^i$ of degree $m$ on $[0,1]$, the Bernstein
coefficients are $\sum_{i\le j}a_i\binom ji/\binom mi$;
the polynomial lies between their minimum and maximum. Applying
the same formula in each variable proves the displayed bounds
with rational arithmetic. The companion certificate records the
exact coefficient extrema and the identities used here.

There is therefore a unique $\tau_*\in I$ with $R(\tau_*)=0$,
and the larger critical point of $g(\cdot,\tau_*)$ lies in $P$.
The repeated root forced by~\eqref{CMR-eq:real-three-discriminant}
cannot be the local maximum: indeed,
\[
 g(0,t)=-(t+1)<0,
 \qquad g(1/3,t)=\frac{8(t+1)^2(3-4t)}{27}>0.
\]
It is the local minimum $p_*$. The remaining simple root $p_0$
lies in $(0,1/3)$, so
\[
 g(p,\tau_*)=
 \tau_*(4\tau_*+1)^2(p-p_0)(p-p_*)^2\ge0
 \qquad(p\ge1/3).
\]
Equations~\eqref{CMR-eq:real-three-left-value} and
\eqref{CMR-eq:real-three-kink} prove feasibility at $\tau_*$ for
every $0<p<1$. Compactness gives $p=0,1$.

At $p=p_*$ the kink strictly maximizes~\eqref{CMR-eq:real-three-concave};
the left inequality is witnessed throughout $P\times I$ by
$2pt(1+2qt)-q(1+qt)>1$, and the right inequality was proved above.
The negative $t$-derivative in~\eqref{CMR-eq:real-three-isolation}
therefore excludes all scales immediately above $\tau_*$.
An extension at any larger scale could be mixed with $I_3/4$ to
produce one immediately above $\tau_*$, a contradiction.

\smallskip\noindent\emph{Effects, uniqueness and dimension.}
At the worst pair set $p=p_*$, $q=1-p_*$, $t=\tau_*$ and
\[
 C=\begin{pmatrix}0&x&0\\x&y&0\\0&0&z\end{pmatrix},\qquad
 x=\frac q{2\sqrt p},\quad
 y=4pt^2+\frac{q^2}{4p}-1,\quad z=2pt-1.
\]
The effects are $F_{s,u}=[I+t(sA_1+uA_2)+suC]/4$.
The same-sign $2\times2$ determinants vanish; their remaining
scalar entries are $4pt>0$ and zero. The opposite-sign Schur
complement has zero determinant and positive diagonal entries.
For example, throughout $P\times I$,
$2p-4p^2t^2-q^2/2>33/100$ and $d>1/4$.
Thus the four effect ranks are $2,1,2,2$.

Strict maximization forces $x$, and positivity then forces $y,z$
to their least permitted values. Symmetrization preserves the
diagonal entries of $C$ and $\operatorname{Re}C_{01}$.
In an unsymmetrized optimum, the zero last diagonal entry of
$F_{--}$ forces its last row and column to vanish. The remaining
determinant is $-(\operatorname{Im}C_{01})^2$, so that imaginary
part also vanishes. This proves uniqueness among complex effects.
The rank sum supplies a Naimark dilation of dimension seven, and
the ranks of the label projections in any dilation give the
matching lower bound.
\end{proof}

The sextic value is the exact optimum for the real $3\times3$
involution class. It remains an upper bound for the unrestricted
problem, which permits arbitrary contractions, complex entries
and all source-corner dimensions. The earlier cubic example at
$p=5/6$ and its complete proof remain unchanged.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[anchor=west,font=\bfseries,text=Ink] at (0,2.6)
 {The universal interval and the exact real involution class};
 \node[anchor=west,font=\footnotesize] at (0,2.08)
 {Universal two-observable scale: shown interval $0.60\le t\le0.71$};
 \fill[Teal!22] (0,1.32) rectangle (1.8034,1.68);
 \fill[Amber!20] (1.8034,1.32) rectangle (8.92295,1.68);
 \fill[Coral!18] (8.92295,1.32) rectangle (11,1.68);
 \draw[Teal,thick] (1.8034,1.15)--(1.8034,1.85);
 \draw[Coral,thick] (8.92295,1.15)--(8.92295,1.85);
 \node[anchor=north,Teal,font=\footnotesize] at (1.8034,1.12)
 {$\gamma=(\sqrt5-1)/2$};
 \node[anchor=north,Coral,font=\footnotesize] at (8.92295,1.12)
 {$\tau_*$};
 \node[font=\footnotesize] at (5.35,1.5) {Universal optimum remains open};
 \node[anchor=west,font=\footnotesize] at (0,.45)
 {Class certificate at $t=\tau_*$: $g(p,\tau_*)=a(p-p_0)(p-p_*)^2\ge0$};
 \draw[->,Ink] (1,-1.45)--(11.5,-1.45) node[right] {$p$};
 \draw[->,Ink] (1,-1.45)--(1,.15);
 \node[rotate=90,font=\footnotesize] at (.50,-.65) {$g(p,\tau_*)$};
 \draw[Blue,thick] plot[smooth] coordinates {
(1.00000,-0.79233) (1.16667,-0.73805) (1.33333,-0.69057) (1.50000,-0.64964) (1.66667,-0.61500) (1.83333,-0.58640) (2.00000,-0.56357) (2.16667,-0.54627) (2.33333,-0.53424) (2.50000,-0.52721) (2.66667,-0.52494) (2.83333,-0.52717) (3.00000,-0.53364) (3.16667,-0.54409) (3.33333,-0.55828) (3.50000,-0.57594) (3.66667,-0.59681) (3.83333,-0.62065) (4.00000,-0.64719) (4.16667,-0.67618) (4.33333,-0.70736) (4.50000,-0.74048) (4.66667,-0.77528) (4.83333,-0.81150) (5.00000,-0.84889) (5.16667,-0.88719) (5.33333,-0.92614) (5.50000,-0.96550) (5.66667,-1.00499) (5.83333,-1.04438) (6.00000,-1.08339) (6.16667,-1.12178) (6.33333,-1.15928) (6.50000,-1.19565) (6.66667,-1.23062) (6.83333,-1.26394) (7.00000,-1.29535) (7.16667,-1.32460) (7.33333,-1.35143) (7.50000,-1.37558) (7.66667,-1.39681) (7.83333,-1.41484) (8.00000,-1.42943) (8.16667,-1.44032) (8.33333,-1.44725) (8.50000,-1.44997) (8.66667,-1.44822) (8.83333,-1.44174) (9.00000,-1.43028) (9.16667,-1.41359) (9.33333,-1.39140) (9.50000,-1.36346) (9.66667,-1.32951) (9.83333,-1.28930) (10.00000,-1.24257) (10.16667,-1.18907) (10.33333,-1.12854) (10.50000,-1.06071) (10.66667,-0.98535) (10.83333,-0.90218) (11.00000,-0.81096)
 };
 \draw[Coral,dashed] (8.51958,-1.68)--(8.51958,.05);
 \fill[Coral] (8.51958,-1.45) circle (2pt);
 \node[below,font=\footnotesize] at (1,-1.48) {$1/3$};
 \node[below,font=\footnotesize] at (11,-1.48) {$1$};
 \node[below,Coral,font=\footnotesize] at (8.51958,-1.68)
 {$p_*=0.8346387739\ldots$};
 \node[anchor=west,font=\footnotesize] at (0,-2.35)
 {The double root identifies the worst pair; all other class parameters have room to increase $t$.};
\end{tikzpicture}
\caption{Theorem~\ref{CMR-thm:golden-two-source} improves the universal
lower bound to $\gamma=0.6180339887\ldots$.
Theorem~\ref{CMR-thm:real-three-involution-class} determines the exact
optimum of the real $3\times3$ involution class. The cubic in the lower
panel is nonnegative for $p\ge1/3$, and has its double zero at the unique
worst parameter. The region $p<1/3$ is handled by the positive
stationary value~\eqref{CMR-eq:real-three-left-value}.}
\label{CMR-fig:real-involution-class}
\end{figure}

\section{Examples separating the trace and norm costs}
\label{sec:examples}
\begin{example}[Two coefficients with an infinite canonical block]\label{ex:infinite-envelope}
On $\ell_2(\N)$ let
\[
 D=\diag(2^{-n})_{n\ge1},\qquad S_{n,n+1}=2^{-n},
 \qquad E=\operatorname{span}_\C\{D,S\}.
\]
Then $\dim_\C E=2$ and $\rho_0(E)=\rho(E)=4/3$. Indeed,
\[
 \|aD+bS\|_\HS^2=(|a|^2+|b|^2)/3,
 \qquad\|aD+bS\|^2\ge(|a|^2+|b|^2)/4,
\]
and $D$ attains the ratio. Odd functional calculus first gives $P_1=\lim_k(2D)^{2k+1}$, then every coordinate projection by removing the preceding eigenvalues. Ternary products with $S$ and $S^*$ give adjacent matrix units and then every matrix unit. Thus the generated TRO is the simple algebra $\K(\ell_2)$, which is its own nonzero ternary envelope. Corollary~\ref{cor:accuracy-limit} implies that both sides of increasingly accurate finite models diverge, although the intrinsic dimension and stable rank remain fixed.
\end{example}

\begin{example}[Bounded fourth moments and growing trace]\label{ex:moment-gap}
Choose distinct positive numbers $d_2,\ldots,d_N$ comparable to $N^{-1/4}$ with $\sum_{j=2}^Nd_j^4\le1$. Put
\[
 D_N=\diag(1,d_2,\ldots,d_N),\qquad S_N=e_1v^*,
 \quad v_1=0,\quad\|v\|_2=1,
\]
where every other coordinate of $v$ is nonzero. The first row gives
$\|aD_N+bS_N\|\ge\sqrt{|a|^2+|b|^2}$.
The generated TRO is $M_N$: odd interpolation produces its diagonal matrix units, while $S_N$ joins the first coordinate to every other one. Its simplicity makes this representation canonical. Hence
\[
 \rho_0(E_N)=\sum_jd_j^2\asymp\sqrt N,
 \qquad
 \Theta_2(E_N)\le(\sqrt2+1)^2<6.
\]
The second bound follows from $\|D_N\|_{S_4}\le2^{1/4}$, $\|S_N\|_{S_4}=1$ and Cauchy--Schwarz in $(a,b)$. Consequently the moment volume, finite norm-model and martingale estimates remain bounded independently of $N$. Preserving the increasing trace form retains its separate cost.

The infinite version $D=\diag(j^{-\alpha})$, $1/4<\alpha\le1/2$, with $S=e_1v^*$ for a unit vector $v\in\ell_2$, $v_1=0$ and all other coordinates nonzero, has a compact canonical block and finite $\Theta_2$, while $D\notin S_2$. The spectral-count model and volume bounds apply; a Hilbert--Schmidt complete realization is excluded by Theorem~\ref{thm:trace-cone}.
\end{example}

\section{The remaining joint dimension profile}
For $0<\varepsilon<1$, let $\mathfrak M(r,\rho,\varepsilon)$ be the supremum, over $r$-dimensional Hilbert--Schmidt operator spaces with their specified trace form of largest stable rank at most $\rho$, of the least $\max(s,t)$ of a trace-preserving complete contraction into $M_{s,t}$ with complete lower bound $1-\varepsilon$.

\begin{question}\label{question:full-model-profile}
What is the order of $\mathfrak M(r,\rho,\varepsilon)$ throughout the joint range of dimension, stable rank and accuracy?
\end{question}
Theorem~\ref{thm:sharp-lower} determines the $r^2\rho$ dependence at fixed distortion along arbitrarily large stable-rank budgets. Proposition~\ref{prop:diagonal-model} determines the diagonal scale $r\rho$, and Example~\ref{ex:infinite-envelope} forces an accuracy cost even at $(r,\rho)=(2,4/3)$. The spectral counts in~\eqref{eq:spectral-side-count} retain information that these three scalar parameters discard.

\appendix
\section{The trace factor in the finite Gaussian estimate}
\label{app:trace-small-ball}
We prove the real symmetric assertion in the stronger form
\begin{equation}\label{eq:explicit-trace-small-ball}
 -\log\mathbb P\{\|X\|\le R\}
 \le s\left\{\frac{160}{R^2}e^{-5329R^2/40000}
              +\frac{507}{R^2}e^{-5329R^2/20000}\right\},
 \quad R\ge83/10,
\end{equation}
where $s=\tr W$. The curvature and resolvent bounds are the specified analytic inputs from Sra~\cite[Appendix~B]{SraDet2026}. The calculation below retains the variance trace at the steps where matrix order enters.
\begin{proof}[Proof of Lemma~\ref{lem:trace-small-ball}]
We retain the variance trace in the proof of
\cite[Appendix B.1 and B.5--B.7]{SraDet2026}.
The curvature estimate, the matrix-weighted Poincar\'e inequality
and the resolvent continuation in that proof are dimension-free.
Only the moment and spectral-tail estimates introduce the matrix
order.  The following computation gives their trace versions.

For every integer $j\ge1$, Gaussian integration by parts gives
\begin{equation}\label{CMR-eq:trace-moments}
 \mathbb E\operatorname{tr}X^{2j}
 \le(2j-1)!!\,\|W\|_{\mathrm{op}}^{j-1}
                \operatorname{tr}W
 \le(2j-1)!!\,s.
\end{equation}
Indeed, the integration-by-parts expansion is a sum, over
$0\le\ell\le2j-2$, of
$\mathbb E\sum_i\operatorname{tr}
(U_iX^\ell U_iX^{2j-2-\ell})$.
In an eigenbasis of $X$, weighted arithmetic--geometric mean and
the symmetry of $|(U_i)_{uv}|^2$ bound each summand in absolute
value by
$\mathbb E\operatorname{tr}(W|X|^{2j-2})$.
This is at most
$\|W\|_{\mathrm{op}}\mathbb E\operatorname{tr}|X|^{2j-2}$.
Induction starts with $\mathbb E\operatorname{tr}X^2=s$.

If Gaussian coefficient measure is tilted by an even convex
potential, every nonnegative even convex observable has smaller
expectation.  To verify the assertion, apply the Gaussian
correlation inequality to a convex symmetric sublevel set of the
observable and to each convex symmetric superlevel set of the
tilting density, then integrate the latter sets and the resulting
tail comparison.  Apply this to $\operatorname{tr}X^{2j}$.
Consequently, for $Y_t=tX/R$ under every even convex tilt used below,
\begin{equation}\label{CMR-eq:tilt-trace}
 \mathbb E_\mu\operatorname{tr}Y_t^2\le st^2/R^2,
 \qquad
 \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}
 \le\tfrac32s\exp[-b^2R^2/(2t^2)]
 \quad(bR/t\ge4).
\end{equation}
For the second estimate, use \eqref{CMR-eq:trace-moments} and
Markov's inequality with the integer $j$ nearest to
$b^2R^2/(2t^2)$.  The elementary bound
$(2j-1)!!\le\sqrt2(2j/e)^j$ gives the factor
$\sqrt2e^{1/60}<3/2$ when $bR/t\ge4$.

Here are the remaining quantities in the argument, so the location
of every trace factor is explicit.  For $0<b<a<1$, put
$L=(1-a)^{-1}$, $w=a-b$, and
\[
 h_a(x)=\begin{cases}
 0,&x\le a,\\
 -\log((1-x)/(1-a))-L(x-a),&a<x<1,
 \end{cases}
 \qquad v_a(x)=h_a(x)+h_a(-x).
\]
For $\beta>0$, tilt by
$\beta L^2\operatorname{tr}Y_t^2/2+
(1+\beta^{-1})\operatorname{tr}v_a(Y_t)$ on
$\|Y_t\|_{\mathrm{op}}<1$, and let $Z_t$ be its Gaussian
normalizing integral.  The clipped-resolvent calculation
\cite[Lemma B.4]{SraDet2026} gives matrix-weighted curvature
$1-L^2t^2/R^2$.  Set
\[
 z_t=\frac{t^2}{R^2-L^2t^2},\qquad
 \ell(z)=\frac{2}{1+\sqrt{1-4z}},\qquad
 \delta_t=\ell(z_t)-1.
\]
The inverse-weight test gives
$I\preceq\mathbb E_\mu(I-Y_t)^{-1}\preceq\ell(z_t)I$.
For $F_t=\min\{I,(|Y_t|-bI)_+/w\}$ and
$Q_t=(I-Y_t^2)^{-1}$, the spectral divided-difference calculation
in \cite[equation (B.11)]{SraDet2026} gives
\[
 \mathbb E_\mu\sum_i\operatorname{tr}
 ((\partial_iF_t)(I-Y_t)^{-1}(\partial_iF_t))
 \le\frac{2t^2}{R^2(1-b)^2}
       \mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)
 +\frac{2t^2}{R^2(1-a^2)w^2}
       \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}.
\]
The weighted mean term is at most
$3\mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}}
+(3/2)\delta_t\mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)$.
Thus, writing $z=(R^2-L^2)^{-1}$ and $\delta=\ell(z)-1$, one obtains
\[
 \mathbb E_\mu\operatorname{tr}(F_tQ_tF_t)
 \le C_{a,b}(R)
       \mathbb E_\mu\operatorname{tr}\mathbf1_{\{|Y_t|>b\}},
 \qquad
 C_{a,b}(R)=
 \frac{3+2z/((1-a^2)w^2)}
      {1-3\delta/2-2z/(1-b)^2},
\]
provided the denominator is positive.  These estimates contain no
matrix-order factor.  Since
$xv_a'(x)\le2(1-x^2)^{-1}\mathbf1_{\{|x|>a\}}$,
\eqref{CMR-eq:tilt-trace} yields
\[
 -\frac{d}{dt}\log Z_t
 \le s\left\{\frac{\beta L^2t}{R^2}
 +\frac{3(1+\beta^{-1})C_{a,b}(R)}{t}
       e^{-b^2R^2/(2t^2)}\right\}.
\]
Integration and
$\int_0^1e^{-c/t^2}\,dt/t\le e^{-c}/(2c)$ show
\[
 -\log Z_1\le s[\beta A_R+(1+\beta^{-1})B_R],
 \quad A_R=\frac{L^2}{2R^2},\quad
 B_R=\frac{3C_{a,b}(R)}{b^2R^2}e^{-b^2R^2/2}.
\]
Optimizing at $\beta=\sqrt{B_R/A_R}$ gives
$s(2\sqrt{A_RB_R}+B_R)$.  Since the tilt is nonnegative,
$Z_1\le\mathbb P(\|X\|_{\mathrm{op}}\le R)$.
With $a=4/5$, $b=73/100$ and $R\ge83/10$,
$C_{a,b}(R)\le90$ gives
\eqref{eq:explicit-trace-small-ball}.  The smoothing and boundary limits
of \cite[Appendix B.7]{SraDet2026} apply unchanged: the barrier
power exceeds one, and the resolvents have first-order poles.

For $R\ge10$ the braces in \eqref{eq:explicit-trace-small-ball} are
at most $e^{-R^2/10}$. Indeed, they are bounded by
\[
 667R^{-2}e^{-5329R^2/40000}\le e^{-R^2/10},
\]
because $667/100<e^3$ and $(5329/40000-1/10)100>3$.
For $R=10\sqrt{1+\log_+(s/n)}$, therefore,
$s e^{-R^2/10}\le e^{-10}n\le n$.
The case $s=0$ is deterministic. Complex realification doubles the trace and preserves operator norm. Hermitian dilation of a rectangular family adds its two equal variance traces, proving the remaining assertions.
\end{proof}

\end{document}